\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=1in,bottom=.98in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,tikz,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{gold}{HTML}{8A6A00}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\what}{\hat w}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\pa}{\mathbin{\|}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\addvspace{3pt plus 1pt}\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\tikzset{plane/.style={dim!38,line width=.35pt},arc/.style={rust,line width=.75pt},ray/.style={ink,line width=1.2pt},
plus/.style={circle,draw=wave,fill=wave,inner sep=0pt,minimum size=4.3pt},
minus/.style={circle,draw=wave,fill=white,line width=.7pt,inner sep=0pt,minimum size=4.3pt}}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\footnote{ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}. See ``A note on process'' for authorship and review status.}\hfill{\small\sffamily\color{dim}January 2, 2027}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}
\newcommand{\shorttitle}{Is the amplitude a single integral?}
\hypersetup{pdftitle={Is the amplitude a single integral?},pdfauthor={Adam Guetz}}

\pdftrailerid{}
\begin{document}
\front{Is the amplitude a single integral?}{Eight particles and $k=2$}

\noindent The BCFW recursion writes a tree amplitude of planar $\mathcal N=4$ super Yang--Mills theory as a sum of simple terms. It can be used in different ways. They give different sums with the same value. For six particles and $k=1$, where three of the gluons have negative helicity, one can see why. The amplitude is an integral \cite[Section~7.4.7]{ABL},
\begin{equation}\label{eq:six}
\frac1{2\pi i}\int_{i\R}\frac{dx}{p_1(x)\cdots p_6(x)},\qquad p_i(x)=c_i+xK_i .
\end{equation}
The numbers $c_i$ are positive, and the signs of the numbers $K_i$ alternate. So the zeros of $p_1,p_3,p_5$ lie on one side of the contour, and the zeros of $p_2,p_4,p_6$ on the other (Figure~\ref{fig:six}). If we close the contour on the left, we get the three terms of one BCFW formula. If we close it on the right, we get the three terms of the other one.

For $k>1$ Arkani-Hamed, Bai and Lam call the search for such an integral an outstanding problem \cite[Section~7.4.8]{ABL}. For $n=k+5$ particles the $p_i$ are still linear, and they guessed a contour that agreed with their numerical computations. The first case with quadratic $p_i$ is $n=8$ and $k=2$. This paper gives an integral for it.

\begin{figure}[h!]
\centering
\begin{tikzpicture}[scale=1,>=stealth]
\draw[dim!55,line width=.5pt] (-6.1,0)--(6.1,0);
\draw[ray] (0,-1.15)--(0,1.15);
\draw[ray,->] (0,.5)--(0,.72);
\draw[rust,line width=.75pt] (0,1.15) arc[start angle=90,end angle=270,x radius=5.3,y radius=1.15];
\draw[rust,line width=.75pt,densely dashed] (0,1.15) arc[start angle=90,end angle=-90,x radius=5.3,y radius=1.15];
\foreach \x/\i in {-4.1/5,-2.6/1,-1.2/3}{\node[plus] at (\x,0) {};\node[below=3pt,gold,font=\small] at (\x,0) {$x_\i$};}
\foreach \x/\i in {1.5/6,2.9/2,4.2/4}{\node[plus] at (\x,0) {};\node[below=3pt,gold,font=\small] at (\x,0) {$x_\i$};}
\fill[ink] (0,0) circle[radius=.07];
\node[ink,font=\small,anchor=north west] at (.02,-.06) {$0$};
\node[rust,font=\small] at (-2.3,.55) {left: $1,3,5$};
\node[rust,font=\small] at (2.3,.55) {right: $2,4,6$};
\end{tikzpicture}
\caption{Six particles, $k=1$. The point $x_i$ is the zero of $p_i$. One integral gives two BCFW formulas.}\label{fig:six}
\end{figure}

\lead{The setting} Let $Z$ be a real $6\times8$ matrix with positive maximal minors, $C$ a real $2\times8$ matrix with positive $2\times2$ minors, and $Y=CZ\tr$. So the row space of $Y$ is a point inside the amplituhedron \cite{AT}. The amplitude is the value of the canonical form at $Y$. As a number it is defined like this: add four rows $V$ to $Y$ such that the square matrix has determinant one. Then the points near $Y$ are $Y+MV$ with $2\times4$ matrices $M$, and at $M=0$ the canonical form is the amplitude times $d^8M$. Let the rows of the $2\times8$ matrix $K$ be a basis of the kernel of $Z$, with the scale that we fix in Section~\ref{sec:corners}. Then the matrices over the same point $Y$ are
\[
C+xK,\qquad x=\begin{pmatrix}w\\y\end{pmatrix}\ \text{ a $2\times2$ matrix with the rows $w$ and $y$.}
\]
For $i=1,\dots,8$ let $p_i(x)$ be the minor of the columns $i$ and $i+1$ of $C+xK$. Here and below, column $9$ of a matrix is minus its column $1$. Up to its sign, every term of a BCFW formula is a residue of
\begin{equation}\label{eq:form}
\frac{d^2w\,d^2y}{p_1(x)\,p_2(x)\cdots p_8(x)}
\end{equation}
at a point $x$ where several of the $p_i$ are zero \cite{ACCK,Lam,MMP}. We choose the rows of $C$ such that the second row starts with $0$ and the first row with a positive number. We integrate over $w$ first, for real $y$ near $0$. This gives a rational function $R$ of $y$, and then we integrate this function over imaginary $y$:
\begin{equation}\label{eq:integral}
R(y)=\Big(\frac1{2\pi i}\Big)^2\int_{i\R^2}\frac{d^2w}{p_1\cdots p_8},\qquad\qquad I=\Big(\frac1{2\pi i}\Big)^2\int_{i\R^2}R(y)\,d^2y .
\end{equation}
Let $\br{abcd}=\det(Y_1,Y_2,Z_a,Z_b,Z_c,Z_d)$, with the two rows of $Y$ and four columns of $Z$.

\begin{theorem}\label{thm:main}
Suppose that the eight brackets
\[
\br{1236},\ \br{2347},\ \br{3458},\ \br{1456},\ \br{2567},\ \br{3678},\ \br{1478},\ \br{1258}
\]
are negative.
\begin{enumerate}
\item For real $y$ near $0$ the integral $R(y)$ converges absolutely. It is a rational function of $y$, and this function has no poles at imaginary $y$.
\item The integral $I$ of this function converges absolutely, and it is the amplitude.
\item At a general point, we get the $20$ terms of the BCFW formula $T$ in Table~\ref{tab:cells} if we close the contour on the left. If we close it on the right, we get the $20$ terms of the formula $T+1$, in which every label is increased by one.
\end{enumerate}
\end{theorem}

So it is the same picture as for $n=6$ and $k=1$. Section~\ref{sec:contour} explains what \emph{left} and \emph{right} mean for two variables. In our test the eight signs were right at $72$ percent of the random points. If one of them is wrong, $I$ can be a different number (Section~\ref{sec:limits}).

We can also begin with another label than $1$. With the first label $j$ the integral gives the formula $T+j-1$ on the left and the formula $T+j$ on the right. So the eight integrals connect the eight formulas $T,T+1,\dots,T+7$ to a ring.

\lead{The idea} The poles of $R$ lie on $20$ curves in the plane of $y$, which are hyperbolas and pairs of lines. On each curve the contour singles out an arc, and $I$ is the sum of the residues at certain points on the arcs. If such a point lies on two arcs, the two residues cancel. What remains are $20$ points that lie on exactly one arc. We show that these are the same $20$ points wherever the eight signs are right. Then one example is enough to see which they are.

\lead{What was known} If the $p_i$ are linear, the Jeffrey--Kirwan residue selects the right residues \cite{FLP,MMP}. Mohammadi, Monin and Parisi ask for a procedure that does this for all $n$ and $k$ \cite[Question~1.1]{MMP}. Here the arcs do it, as long as the eight signs are right.

\section{Eight corners}\label{sec:corners}

For vectors in the plane let $a\wedge b=a_1b_2-a_2b_1$. Let $K_i$ be the column $i$ of $K$. The minors of $K$ and of $Z$ are the same up to signs: we can scale $K$ such that $K_a\wedge K_b$, for $a<b$, is $(-1)^{b-a-1}$ times the minor of $Z$ without the columns $a$ and $b$. So $K_a\wedge K_b$ is positive if $b-a$ is odd, and negative if $b-a$ is even. This is also true for $b=9$ and $a>1$.

For each $i$ there is exactly one $x$ for which the columns $i$ and $i+1$ of $C+xK$ are both zero. We call it $x_i$, with the rows $w_i$ and $y_i$. Then
\begin{equation}\label{eq:corner}
p_i(x)=\kappa_i\det(x-x_i)=\kappa_i\,(w-w_i)\wedge(y-y_i),\qquad \kappa_i=K_i\wedge K_{i+1}>0 .
\end{equation}
We call $x_1,\dots,x_8$ and also $y_1,\dots,y_8$ the \emph{corners}, and the point $x=0$ or $y=0$ the \emph{start}. Put $D_{ij}=\det(x_i-x_j)$.

\lead{Signs} For neighbors $D_{i,i+1}=0$, because both matrices $C+x_iK$ and $C+x_{i+1}K$ have the column $i+1$ equal to zero. In the same way $D_{18}=0$. For the other pairs $\kappa_i\kappa_jD_{ij}=\kappa_i\,p_j(x_i)$ is the minor with the columns $i,i{+}1,j,j{+}1$ of the $4\times8$ matrix with the rows of $K$ and $C$, because there we can replace $C$ by $C+x_iK$. Up to its sign this minor is the bracket of the other four labels. The signs fit together such that
\begin{equation}\label{eq:bracket}
\kappa_i\kappa_jD_{ij}=\br{\text{the other four labels}},
\end{equation}
with the labels in increasing order. If $i$ and $j$ are two or four apart, around the circle of the eight labels, then the other labels form two pairs of neighbors. Such brackets are positive inside the amplituhedron \cite{AT}. The eight brackets in Theorem~\ref{thm:main} belong to the corners that are three apart. Let $U$ be the set of all $(C,K)$ for which they are negative. So in $U$
\begin{equation}\label{eq:parity}
D_{ij}>0\ \text{ if $i\ne j$ have the same parity},\qquad D_{ij}\le0\ \text{ if they have different parity.}
\end{equation}

\lead{The line $L$} Let $c'$ be the second row of $C$. We have $c'_1=0$, and $c'_i>0$ for $i\ge2$ because the minors of $C$ are positive. The corner $y_i$ is the solution of $y\cdot K_i=-c'_i$ and $y\cdot K_{i+1}=-c'_{i+1}$. So $y_1$ and $y_8$ lie on the line
\[
L=\{y:\ y\cdot K_1=0\}
\]
through the start. We mix the rows of $K$ such that $K_1=(0,-1)$, without changing the minors, and write $y=(s,t)$. Then $L$ is the line $t=0$, and the first entry of $K_i$ is $K_1\wedge K_i$. So at the corner $y_i$ we have $\kappa_i\,t=c'_i\,K_1\wedge K_{i+1}-c'_{i+1}\,K_1\wedge K_i$. With the signs above this gives
\begin{equation}\label{eq:sides}
s<0=t\ \text{ at } y_1,y_8,\qquad t>0\ \text{ at }y_3,y_5,y_7,\qquad t<0\ \text{ at }y_2,y_4,y_6 .
\end{equation}

\begin{lemma}\label{lem:triangles}
Let $a<b<c$. If $b$ has a different parity than $a$ and $c$, then the triangle with the corners $y_a,y_b,y_c$ contains the start in its interior. If not, the start is neither in the triangle nor on its boundary.
\end{lemma}

\begin{proof}
Up to a rotation by a right angle $\kappa_iy_i$ is $c'_iK_{i+1}-c'_{i+1}K_i$. So
\[
\kappa_i\kappa_l\;y_i\wedge y_l=(c'_iK_{i+1}-c'_{i+1}K_i)\wedge(c'_lK_{l+1}-c'_{l+1}K_l) .
\]
For $i<l$ each of the four products on the right has the sign $(-1)^{l-i-1}$ or is zero, and they are all zero only for $i=1$, $l=8$. The start is in the interior of the triangle if and only if $y_a\wedge y_b$, $y_b\wedge y_c$ and $y_c\wedge y_a$ have the same sign. The signs are $(-1)^{b-a-1}$, $(-1)^{c-b-1}$ and $-(-1)^{c-a-1}$, unless $a=1$ and $c=8$. They agree if and only if $b-a$ and $c-b$ are odd. Otherwise the start is not on the boundary either, because no side of the triangle lies on a line through the start. In the case $a=1$, $c=8$ the triangle meets $L$ only between $y_1$ and $y_8$, and these two corners lie on the same side of the start.
\end{proof}

There are $20$ such triples $a<b<c$, and we call them \emph{alternating}. The corner $b$ is their \emph{middle corner}.

\section{The first row}\label{sec:first}

For three corners $g=\{a,b,c\}$ let $\beta_a,\beta_b,\beta_c$ be the barycentric coordinates of $y$ in their triangle: $\beta_a+\beta_b+\beta_c=1$ and $\beta_ay_a+\beta_by_b+\beta_cy_c=y$. They are affine functions of $y$. Let
\begin{equation}\label{eq:q}
q_g(y)=D_{ab}\beta_a\beta_b+D_{bc}\beta_b\beta_c+D_{ac}\beta_a\beta_c .
\end{equation}
Then for all $w$
\begin{equation}\label{eq:sum}
\sum_{i\in g}\frac{\beta_i(y)}{\kappa_i}\,p_i(w,y)=q_g(y) .
\end{equation}
Indeed the left side is $\sum\beta_i(w-w_i)\wedge(y-y_i)$. It does not depend on $w$, because $\sum\beta_i(y-y_i)=0$. For $w=\sum\beta_iw_i$ it is the right side. At the start all $p_i$ are positive. So $q_g(0)>0$ for the $20$ alternating triples.

On the curve $q_g(y)=0$ the three lines $p_a=0$, $p_b=0$, $p_c=0$ in the plane of $w$ meet in one point, by \eqref{eq:sum}. We call it $\what_g(y)$. Let $N_g$ be twice the area of the triangle.

\lead{Moved corners} Later we also need eight corners near $x_1,\dots,x_8$ that do not come from a matrix $C+xK$. Then we keep the numbers $\kappa_i$ and define the $p_i$ by \eqref{eq:corner}. If the movement is small, all $p_i$ are still positive at the start, and the start is still in the interior of the same $20$ triangles and outside the others. The next lemma uses nothing else.

\begin{lemma}\label{lem:first}
For real $y$ near $0$ the integral $R(y)$ converges absolutely, and
\begin{equation}\label{eq:R}
R(y)=\sum_\Delta\frac{c_\Delta(y)}{\prod_{g\in\Delta}q_g(y)} .
\end{equation}
Here each $\Delta$ is a set of six alternating triples, and $c_\Delta$ is a polynomial of degree at most $5$. If $y$ lies on the curve $q_g=0$ of an alternating triple $g$, but on none of the other $19$ curves, then
\begin{equation}\label{eq:polar}
\sum_{\Delta\ni g}\frac{c_\Delta(y)}{\prod_{h\in\Delta,\,h\ne g}q_h(y)}=\frac1{\kappa_a\kappa_b\kappa_c\,|N_g|\,\prod_{l\notin g}p_l(\what_g(y),y)} .
\end{equation}
\end{lemma}

\begin{proof}
For real $y$ near $0$ and $w=i\omega$ the real part of $p_i$ is $p_i(0,y)>0$. The imaginary part is $\kappa_i\,\omega\wedge(y-y_i)$, and no more than two of the eight vectors $y-y_i$ are parallel. So the integral converges absolutely. We write $1/p_i=\int_0^\infty e^{-\lambda_ip_i}d\lambda_i$. Then $1/(p_1\cdots p_8)$, as a function of $\omega$, is the Fourier transform of the image of the measure $e^{-\sum\lambda_ip_i(0,y)}d^8\lambda$ on $\R^8_{\ge0}$ under the map $\lambda\mapsto\sum\lambda_i\kappa_i(y-y_i)$. So $R(y)$ is the density of this image at $0$, where it is continuous by dominated convergence. This gives
\[
R(y)=\int_{T_y}e^{-\sum\lambda_ip_i(0,y)},\qquad T_y=\Big\{\lambda\in\R^8_{\ge0}:\ \sum\lambda_i\kappa_i(y-y_i)=0\Big\},
\]
an integral over a cone of dimension six, with the measure $\delta^2(\sum\lambda_i\kappa_i(y-y_i))\,d^8\lambda$. An extreme ray of the cone has at most three entries that are not zero. For $y$ near $0$ the start and $y$ lie in the same triangles and on no side of a triangle. So the extreme rays are spanned by the $20$ vectors $\lambda^g$ with the entries $\beta_i(y)/\kappa_i$ for $i\in g$, and by \eqref{eq:sum} the exponent is $-q_g(y)$ at $\lambda^g$. Cut the cone into simplicial cones $\Delta$ without new rays. We can do this in the same way for all $y$ near $0$, because the $20$ triples determine the faces of the cone. The integral over one of them is $c_\Delta/\prod_{g\in\Delta}q_g$. Here $c_\Delta$ is the volume factor
\begin{equation}\label{eq:volume}
c_\Delta(y)=\pm\frac{\det(\lambda^g_i)_{g\in\Delta,\;i\ne a,b}}{\kappa_a\kappa_b\,(y-y_a)\wedge(y-y_b)}
\end{equation}
for any two labels $a$ and $b$ with $y_a\ne y_b$. The determinant has degree at most $6$ in $y$. The quotient is the same for all $a$ and $b$, and so it is a polynomial, of degree at most $5$.

Now let $g=\{a,b,c\}$. The simplicial cones with the ray $\lambda^g$ form a subdivision of the cone $\R^5_{\ge0}$ with the coordinates $\lambda_l$, $l\notin g$, if we forget the other three coordinates. So for every linear function $f$ of these five coordinates
\[
\sum_{\Delta\ni g}\frac{|\det(\lambda^h_l)_{h\in\Delta,\,h\neq g;\;l\notin g}|}{\prod_{h\in\Delta,\,h\ne g}f(\lambda^h)}=\prod_{l\notin g}\frac1{f(e_l)},
\]
where $e_l$ are the unit vectors. For $y$ near $0$ the signs of the determinants do not change. So this is an identity between rational functions of $y$ and $f$. At a point of the curve $q_g=0$ that is on no other curve we take $f(\lambda)=\sum_{l\notin g}\lambda_l\,p_l(\what_g(y),y)$. Then $f(\lambda^h)=q_h(y)$ by \eqref{eq:sum}. Formula \eqref{eq:volume} with $a,b\in g$ and $(y-y_a)\wedge(y-y_b)=\pm|N_g|\beta_c$ gives the factor $1/(\kappa_a\kappa_b\kappa_c|N_g|)$.
\end{proof}

\section{The curves}\label{sec:curves}

From now on $R$ is the rational function \eqref{eq:R}, for all complex $y$, and $(C,K)$ is in $U$. Let $g=\{a<b<c\}$ be alternating. We use one simple remark several times: \emph{$q_g$ is positive at the start, but $q_g\le0$ on the sides $y_ay_b$ and $y_by_c$ of the triangle}, because of \eqref{eq:q} and \eqref{eq:parity}. Write $q_g(y)=q_g(0)+\ell_g(y)+Q_g(y)$ with a linear function $\ell_g$ and a quadratic form $Q_g$.

\begin{lemma}\label{lem:curves}
Let $(C,K)\in U$, and let $g=\{a<b<c\}$ be an alternating triple.
\begin{enumerate}
\item $|q_g(i\eta)|\ge q_g(0)+|Q_g(\eta)|$ for all $\eta\in\R^2$.
\item The curve $q_g=0$ has two different asymptotic directions, and both are real. If $v$ is one of them, then $y_a$ and $y_c$ lie on different sides of the line $\R v$, and the asymptote with this direction does not go through the start.
\item The line $L$ meets the curve in one point on each side of the start, and it is not parallel to an asymptote.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $Q(\beta)$ be the quadratic form \eqref{eq:q} on all $\beta\in\R^3$, and $B$ its bilinear form. Its matrix has the trace $0$ and the determinant $\frac14D_{ab}D_{bc}D_{ac}\ge0$, and it is not zero. So it has exactly one positive eigenvalue. Let $\beta^0$ and $\beta^0+\gamma$ be the barycentric coordinates of $0$ and $\eta$. Then $Q(\beta^0)=q_g(0)>0$ and $Q(\gamma)=Q_g(\eta)$. With one positive eigenvalue, $B(\beta^0,\gamma)^2\ge Q(\beta^0)Q(\gamma)$. So for $q_g(i\eta)=Q(\beta^0)-Q(\gamma)+2iB(\beta^0,\gamma)$ we get
\[
|q_g(i\eta)|^2\ge\big(Q(\beta^0)-Q(\gamma)\big)^2+4\max\big(0,\,Q(\beta^0)Q(\gamma)\big)=\big(Q(\beta^0)+|Q(\gamma)|\big)^2 .
\]

(ii) Put $\gamma_b=-\gamma_a-\gamma_c$, $D_{ab}=-\lambda$ and $D_{bc}=-\mu$ with $\lambda,\mu\ge0$. Then $Q_g=\lambda\gamma_a^2+(D_{ac}+\lambda+\mu)\gamma_a\gamma_c+\mu\gamma_c^2$. The discriminant is $(D_{ac}+\lambda+\mu)^2-4\lambda\mu>0$. Now let $Q_g(v)=0$. On the line $\R v$ the function $q_g$ is affine, and it is positive at the start. So it is positive at one of the two points where the line leaves the triangle. By the remark above this point lies between $y_a$ and $y_c$, on the third side. At the other point $q_g\le0$. So $q_g$ is not constant on $\R v$. But on an asymptote with the direction $v$ it is constant.

(iii) By \eqref{eq:sides} $y_b$ lies on one side of $L$, and $y_a$ and $y_c$ lie on the other side or on $L$. So $L$ leaves the triangle at two points of the sides $y_ay_b$ and $y_by_c$. There $q_g\le0$, and between them $q_g(0)>0$. So on $L$ the function $q_g$ is a quadratic polynomial with negative leading coefficient, and it has one zero on each side of the start.
\end{proof}

By \eqref{eq:parity} $q_g$ is a product of two affine functions if $g$ contains neighbors. This is so for $18$ of the alternating triples, and their curves are pairs of lines. The curves of $\{1,4,7\}$ and $\{2,5,8\}$ are hyperbolas.

\begin{lemma}\label{lem:converges}
The integral $I$ converges absolutely for all $(C,K)\in U$, and its value is a continuous function on $U$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:curves}(i) $R$ has no poles at imaginary $y$. Let $\eta$ have the length $r\ge1$ and the angle $\theta$. Near an asymptotic direction $\theta_g$ of its curve $|q_g(i\eta)|$ is at least a constant times $r+r^2|\theta-\theta_g|$: the first part comes from the linear function $\ell_g$, which is not zero in this direction by (ii), and the second part from (i). Elsewhere it is at least a constant times $r^2$. Consider one term of \eqref{eq:R} near a direction $v$, and let $m$ be the number of its six curves for which $v$ is an asymptotic direction. The term is at most a constant times
\[
r^5\cdot r^{m-12}\cdot\prod\frac1{1+r|\theta-\theta_g|} ,
\]
with a product over $m$ factors. For $m\ge2$ the integral of this product over $\theta$ is at most a constant times $1/r$, by H\"older's inequality. So the integral over $r\,dr\,d\theta$ converges if $m\le5$.

Let $m=6$. The direction $v$ cannot be asymptotic for all three curves with $h=\{1,2,3\}$, $\{3,4,5\}$ and $\{1,2,5\}$. Otherwise by (ii) any two of the corners $y_1,y_3,y_5$ would lie on different sides of the line $\R v$. Choose an $h$ for which $v$ is not asymptotic. For general $y$ the vectors $\lambda^g$, $g\in\Delta$, are a basis of the space of all $\lambda$ with $\sum\lambda_i\kappa_i(y-y_i)=0$. We expand $\lambda^h$ in this basis with Cramer's rule, and get
\[
\frac{c_\Delta}{\prod_{g\in\Delta}q_g}=\sum_{g\in\Delta}\pm\frac{c_{\Delta(g\to h)}}{q_h\prod_{g'\in\Delta,\,g'\ne g}q_{g'}} .
\]
Here $\Delta(g\to h)$ is $\Delta$ with $h$ in the place of $g$, and $c$ is again given by \eqref{eq:volume}. This is an identity of rational functions, and in the new terms $m\le5$. All constants can be chosen for a whole neighborhood of $(C,K)$. So the part of the integral with $|\eta|>r$ tends to zero uniformly there, and $I$ is continuous.
\end{proof}

\section{Closing the contour}\label{sec:contour}

\begin{figure}[t]
\centering
\begin{tikzpicture}[line join=round]
\begin{scope}[shift={(0.00,0)}]
\draw[dim!60,line width=.5pt] (0,0) circle[radius=3.72];
\draw[plane] (1.66,-1.21)--(1.23,-1.16)--(0.77,-1.09)--(0.30,-1.00)--(-0.18,-0.90)--(-0.65,-0.78)--(-1.12,-0.64)--(-1.56,-0.49)--(-1.97,-0.34)--(-2.36,-0.18)--(-2.70,-0.01)--(-2.99,0.15)--(-3.23,0.31)--(-3.42,0.46)--(-3.49,0.54)--(-3.55,0.61)--(-3.59,0.68)--(-3.61,0.75)--(-3.62,0.81)--(-3.62,0.87);
\draw[plane] (3.62,-0.87)--(3.59,-0.93)--(3.56,-0.98)--(3.51,-1.03)--(3.44,-1.07)--(3.36,-1.11)--(3.27,-1.14)--(3.04,-1.20)--(2.76,-1.23)--(2.43,-1.25)--(2.07,-1.24)--(1.66,-1.21);
\draw[plane] (2.07,0.38)--(1.80,0.71)--(1.50,1.04)--(1.19,1.35)--(0.85,1.64)--(0.50,1.91)--(0.15,2.15)--(-0.21,2.36)--(-0.56,2.54)--(-0.91,2.68)--(-1.07,2.73)--(-1.24,2.78)--(-1.40,2.81)--(-1.55,2.84)--(-1.70,2.85)--(-1.84,2.86)--(-1.98,2.86)--(-2.11,2.84)--(-2.23,2.82)--(-2.35,2.78)--(-2.45,2.74)--(-2.55,2.68)--(-2.64,2.61)--(-2.72,2.54);
\draw[plane] (2.72,-2.54)--(2.80,-2.43)--(2.87,-2.31)--(2.93,-2.17)--(2.96,-2.03)--(2.98,-1.86)--(2.98,-1.69)--(2.96,-1.51)--(2.93,-1.32)--(2.88,-1.12)--(2.81,-0.92)--(2.72,-0.71)--(2.62,-0.50)--(2.51,-0.28)--(2.37,-0.06)--(2.23,0.16)--(2.07,0.38);
\draw[plane] (2.58,1.03)--(2.56,1.27)--(2.52,1.50)--(2.47,1.73)--(2.42,1.95)--(2.35,2.16)--(2.26,2.36)--(2.17,2.55)--(2.07,2.73)--(1.96,2.89)--(1.83,3.04)--(1.70,3.17)--(1.56,3.29)--(1.42,3.39)--(1.26,3.48)--(1.10,3.55)--(0.93,3.60);
\draw[plane] (-0.93,-3.60)--(-0.78,-3.63)--(-0.62,-3.65)--(-0.46,-3.65)--(-0.29,-3.64)--(-0.13,-3.62)--(0.03,-3.58)--(0.19,-3.52)--(0.35,-3.45)--(0.52,-3.37)--(0.68,-3.27)--(0.84,-3.16)--(0.99,-3.04)--(1.14,-2.90)--(1.28,-2.76)--(1.42,-2.60)--(1.56,-2.43)--(1.68,-2.26)--(1.80,-2.07)--(1.92,-1.87)--(2.03,-1.67)--(2.12,-1.47)--(2.21,-1.25)--(2.29,-1.03)--(2.37,-0.80)--(2.43,-0.57)--(2.48,-0.34)--(2.52,-0.11)--(2.55,0.12)--(2.57,0.35)--(2.59,0.57)--(2.59,0.80)--(2.58,1.03);
\draw[plane] (3.14,1.93)--(3.09,2.06)--(3.01,2.19);
\draw[plane] (-3.01,-2.19)--(-2.95,-2.26)--(-2.89,-2.33)--(-2.74,-2.44)--(-2.57,-2.54)--(-2.38,-2.61)--(-2.17,-2.66)--(-1.94,-2.68)--(-1.67,-2.68)--(-1.43,-2.66)--(-1.13,-2.61)--(-0.86,-2.55)--(-0.55,-2.45)--(-0.32,-2.37)--(0.06,-2.20)--(0.32,-2.07)--(0.60,-1.91)--(0.87,-1.74)--(1.14,-1.55)--(1.40,-1.36)--(1.64,-1.16)--(1.96,-0.85)--(2.15,-0.66)--(2.38,-0.39)--(2.57,-0.14)--(2.76,0.15)--(2.90,0.39)--(3.01,0.63)--(3.11,0.89)--(3.17,1.12)--(3.21,1.34)--(3.21,1.55)--(3.19,1.75)--(3.14,1.93);
\draw[plane] (2.07,1.13)--(1.97,0.69)--(1.85,0.24)--(1.69,-0.20)--(1.50,-0.65)--(1.28,-1.10)--(1.04,-1.51)--(0.78,-1.91)--(0.51,-2.27)--(0.37,-2.44)--(0.23,-2.59)--(0.09,-2.73)--(-0.05,-2.87)--(-0.20,-2.99)--(-0.33,-3.09)--(-0.47,-3.18)--(-0.61,-3.26)--(-0.74,-3.33)--(-0.88,-3.38)--(-1.00,-3.42)--(-1.13,-3.44)--(-1.24,-3.44)--(-1.36,-3.44)--(-1.46,-3.41)--(-1.57,-3.37);
\draw[plane] (1.57,3.37)--(1.66,3.32)--(1.74,3.26)--(1.82,3.18)--(1.89,3.09)--(1.95,2.98)--(2.01,2.86)--(2.06,2.73)--(2.09,2.59)--(2.12,2.44)--(2.14,2.28)--(2.15,2.10)--(2.15,1.92)--(2.15,1.74)--(2.13,1.54)--(2.07,1.13);
\draw[plane] (-0.52,-0.72)--(-1.17,-0.56)--(-1.78,-0.37)--(-2.07,-0.27)--(-2.34,-0.17)--(-2.58,-0.06)--(-2.81,0.04)--(-3.01,0.14)--(-3.19,0.24)--(-3.34,0.35)--(-3.46,0.44)--(-3.55,0.53)--(-3.61,0.62)--(-3.64,0.70)--(-3.64,0.78);
\draw[plane] (3.64,-0.78)--(3.62,-0.82)--(3.60,-0.86)--(3.56,-0.90)--(3.52,-0.93)--(3.40,-0.99)--(3.25,-1.04)--(3.07,-1.08)--(2.85,-1.11)--(2.60,-1.12)--(2.31,-1.12)--(2.01,-1.11)--(1.69,-1.09)--(1.34,-1.05)--(0.98,-1.01)--(0.61,-0.95)--(0.24,-0.89)--(-0.15,-0.81)--(-0.52,-0.72);
\draw[plane] (3.22,0.85)--(3.27,1.02)--(3.30,1.19)--(3.30,1.37)--(3.28,1.55)--(3.24,1.73)--(3.17,1.91)--(3.07,2.09)--(2.96,2.25);
\draw[plane] (-2.96,-2.25)--(-2.84,-2.40)--(-2.70,-2.54)--(-2.55,-2.67)--(-2.38,-2.79)--(-2.21,-2.89)--(-2.02,-2.99)--(-1.82,-3.08)--(-1.59,-3.16)--(-1.37,-3.23)--(-1.12,-3.28)--(-0.90,-3.32)--(-0.67,-3.34)--(-0.41,-3.36)--(-0.21,-3.36)--(0.08,-3.35)--(0.30,-3.32)--(0.60,-3.28)--(0.83,-3.23)--(1.06,-3.17)--(1.29,-3.10)--(1.52,-3.02)--(1.74,-2.93)--(1.96,-2.82)--(2.23,-2.67)--(2.42,-2.55)--(2.60,-2.43)--(2.76,-2.30)--(2.96,-2.12)--(3.09,-1.98)--(3.23,-1.79)--(3.33,-1.65)--(3.42,-1.47);
\draw[plane] (-3.42,1.47)--(-3.46,1.37)--(-3.48,1.28)--(-3.50,1.18)--(-3.51,1.09)--(-3.51,1.00)--(-3.51,0.91)--(-3.48,0.78)--(-3.45,0.69)--(-3.40,0.60)--(-3.32,0.48)--(-3.22,0.36)--(-3.14,0.28)--(-3.05,0.21)--(-2.90,0.10)--(-2.67,-0.03)--(-2.42,-0.14)--(-2.14,-0.24)--(-1.85,-0.33)--(-1.49,-0.41)--(-1.13,-0.47)--(-0.79,-0.51)--(-0.40,-0.53)--(-0.05,-0.54)--(0.31,-0.53)--(0.62,-0.50)--(0.96,-0.46)--(1.27,-0.41)--(1.56,-0.34)--(1.84,-0.25)--(2.09,-0.16)--(2.33,-0.05)--(2.54,0.07)--(2.73,0.21)--(2.89,0.35)--(3.03,0.51)--(3.14,0.67)--(3.22,0.85);
\draw[plane] (3.07,2.08)--(3.06,2.01)--(3.03,1.92)--(2.97,1.82)--(2.88,1.70)--(2.76,1.56)--(2.63,1.41)--(2.29,1.08)--(1.85,0.70)--(1.33,0.27)--(0.82,-0.11)--(0.24,-0.52)--(-0.35,-0.92)--(-0.98,-1.30)--(-1.48,-1.59)--(-1.98,-1.85)--(-2.19,-1.95)--(-2.39,-2.04)--(-2.56,-2.10)--(-2.71,-2.14)--(-2.84,-2.17)--(-2.94,-2.17)--(-3.01,-2.16)--(-3.04,-2.14)--(-3.05,-2.12);
\draw[plane] (3.05,2.12)--(3.07,2.08);
\draw[plane] (-1.34,-0.40)--(-1.85,-0.27)--(-2.31,-0.14)--(-2.72,-0.00)--(-3.06,0.13)--(-3.34,0.27)--(-3.44,0.33)--(-3.53,0.39)--(-3.60,0.46)--(-3.64,0.51)--(-3.67,0.57)--(-3.67,0.62);
\draw[plane] (3.67,-0.62)--(3.66,-0.65)--(3.63,-0.69)--(3.59,-0.72)--(3.54,-0.75)--(3.40,-0.80)--(3.21,-0.84)--(2.96,-0.87)--(2.69,-0.89)--(2.37,-0.89)--(2.02,-0.88)--(1.64,-0.86)--(1.24,-0.83)--(0.82,-0.78)--(0.38,-0.72)--(-0.06,-0.65)--(-0.49,-0.58)--(-0.92,-0.49)--(-1.34,-0.40);
\draw[plane] (-1.98,0.18)--(-1.97,-0.19)--(-1.94,-0.57)--(-1.88,-0.95)--(-1.81,-1.31)--(-1.71,-1.66)--(-1.60,-1.99)--(-1.47,-2.31)--(-1.33,-2.59)--(-1.17,-2.85)--(-1.00,-3.08)--(-0.82,-3.28)--(-0.63,-3.44)--(-0.53,-3.51)--(-0.43,-3.57)--(-0.33,-3.62)--(-0.23,-3.66)--(-0.13,-3.69)--(-0.03,-3.71)--(0.07,-3.72)--(0.18,-3.72);
\draw[plane] (-0.18,3.72)--(-0.27,3.71)--(-0.36,3.69)--(-0.54,3.63)--(-0.72,3.54)--(-0.89,3.42)--(-1.05,3.27)--(-1.20,3.09)--(-1.34,2.89)--(-1.47,2.66)--(-1.59,2.41)--(-1.69,2.14)--(-1.78,1.85)--(-1.85,1.53)--(-1.91,1.20)--(-1.95,0.87)--(-1.98,0.53)--(-1.98,0.18);
\draw[plane] (-2.08,-0.36)--(-2.30,-0.76)--(-2.39,-0.95)--(-2.47,-1.14)--(-2.54,-1.33)--(-2.60,-1.51)--(-2.65,-1.68)--(-2.68,-1.84)--(-2.70,-2.00)--(-2.71,-2.14)--(-2.70,-2.28)--(-2.68,-2.40)--(-2.65,-2.51)--(-2.61,-2.61)--(-2.55,-2.70)--(-2.48,-2.77);
\draw[plane] (2.48,2.77)--(2.40,2.83)--(2.32,2.87)--(2.23,2.91)--(2.12,2.93)--(2.01,2.94)--(1.90,2.94)--(1.77,2.92)--(1.64,2.90)--(1.50,2.86)--(1.35,2.81)--(1.21,2.76)--(1.04,2.68)--(0.71,2.50)--(0.38,2.29)--(0.04,2.04)--(-0.31,1.75)--(-0.64,1.44)--(-0.98,1.10)--(-1.29,0.74)--(-1.58,0.38)--(-1.84,0.01)--(-2.08,-0.36);
\draw[plane] (0.22,1.16)--(-0.09,0.88)--(-0.40,0.59)--(-0.70,0.28)--(-0.99,-0.02)--(-1.27,-0.33)--(-1.53,-0.63)--(-1.77,-0.92)--(-1.99,-1.20)--(-2.19,-1.48)--(-2.35,-1.72)--(-2.48,-1.94)--(-2.58,-2.14)--(-2.64,-2.30)--(-2.68,-2.45)--(-2.68,-2.50)--(-2.67,-2.55)--(-2.66,-2.59)--(-2.63,-2.63);
\draw[plane] (2.63,2.63)--(2.59,2.66)--(2.52,2.67)--(2.43,2.67)--(2.34,2.64)--(2.22,2.61)--(2.09,2.55)--(1.95,2.47)--(1.79,2.38)--(1.45,2.16)--(1.06,1.87)--(0.65,1.54)--(0.22,1.16);
\draw[plane] (-2.12,-0.81)--(-1.86,-0.45)--(-1.58,-0.07)--(-1.27,0.30)--(-0.94,0.67)--(-0.59,1.02)--(-0.23,1.36)--(0.14,1.67)--(0.51,1.96)--(0.86,2.20)--(1.20,2.41)--(1.52,2.58)--(1.67,2.64)--(1.81,2.69)--(1.94,2.73)--(2.07,2.76)--(2.18,2.78)--(2.29,2.78)--(2.38,2.77)--(2.46,2.75)--(2.54,2.71)--(2.60,2.66);
\draw[plane] (-2.60,-2.66)--(-2.64,-2.61)--(-2.68,-2.55)--(-2.70,-2.47)--(-2.72,-2.39)--(-2.72,-2.30)--(-2.72,-2.20)--(-2.70,-2.09)--(-2.67,-1.97)--(-2.59,-1.72)--(-2.47,-1.44)--(-2.31,-1.13)--(-2.12,-0.81);
\draw[plane] (1.82,0.31)--(2.00,0.11)--(2.17,-0.09)--(2.33,-0.28)--(2.48,-0.48)--(2.61,-0.67)--(2.72,-0.86)--(2.82,-1.04)--(2.90,-1.22)--(2.97,-1.39)--(3.02,-1.55)--(3.05,-1.71)--(3.06,-1.85)--(3.05,-1.98)--(3.03,-2.10)--(2.98,-2.21)--(2.92,-2.30);
\draw[plane] (-2.92,2.30)--(-2.86,2.36)--(-2.80,2.42)--(-2.72,2.47)--(-2.63,2.50)--(-2.54,2.53)--(-2.43,2.55)--(-2.31,2.57)--(-2.19,2.57)--(-2.05,2.56)--(-1.92,2.54)--(-1.62,2.48)--(-1.30,2.39)--(-0.96,2.26)--(-0.61,2.10)--(-0.25,1.91)--(0.11,1.69)--(0.48,1.45)--(0.84,1.18)--(1.19,0.90)--(1.51,0.61)--(1.82,0.31);
\draw[plane] (-2.69,-1.93)--(-2.73,-2.03)--(-2.76,-2.13)--(-2.78,-2.22)--(-2.79,-2.30)--(-2.79,-2.37)--(-2.77,-2.44)--(-2.74,-2.50)--(-2.70,-2.56);
\draw[plane] (2.70,2.56)--(2.65,2.60)--(2.58,2.64)--(2.51,2.67)--(2.42,2.70)--(2.22,2.74)--(1.69,2.80)--(1.41,2.85)--(1.09,2.93)--(0.14,3.21)--(-0.16,3.28)--(-0.53,3.35)--(-1.01,3.37)--(-1.58,3.29)--(-2.18,3.01);
\draw[plane] (2.18,-3.01)--(2.68,-2.45)--(2.90,-1.72)--(2.88,-1.03)--(2.74,-0.47)--(2.56,-0.05)--(2.39,0.25)--(2.22,0.47)--(2.08,0.63)--(1.94,0.75)--(1.82,0.84)--(1.71,0.91)--(1.60,0.96)--(1.51,0.99)--(1.42,1.02)--(1.25,1.05)--(1.17,1.05)--(1.02,1.04)--(0.81,1.01)--(0.68,0.97)--(0.56,0.93)--(0.27,0.81)--(0.00,0.67)--(-0.28,0.50)--(-0.58,0.30)--(-0.93,0.03)--(-1.25,-0.24)--(-1.57,-0.53)--(-1.88,-0.84)--(-2.15,-1.14)--(-2.37,-1.42)--(-2.56,-1.69)--(-2.63,-1.81)--(-2.69,-1.93);
\draw[plane] (3.02,2.12)--(3.06,2.10)--(3.09,2.08);
\draw[plane] (-3.09,-2.08)--(-3.10,-2.05)--(-3.10,-2.02)--(-3.09,-1.95)--(-3.05,-1.86)--(-2.98,-1.75)--(-2.88,-1.63)--(-2.76,-1.50)--(-2.61,-1.35)--(-2.44,-1.18)--(-2.05,-0.84)--(-1.56,-0.44)--(-1.04,-0.06)--(-0.45,0.36)--(0.16,0.76)--(0.72,1.11)--(1.18,1.38)--(1.71,1.67)--(2.15,1.88)--(2.35,1.97)--(2.54,2.03)--(2.70,2.08)--(2.83,2.12)--(2.93,2.13)--(3.02,2.12);
\draw[plane] (2.51,0.41)--(2.61,0.15)--(2.71,-0.11)--(2.78,-0.38)--(2.84,-0.64)--(2.88,-0.90)--(2.90,-1.15)--(2.90,-1.39)--(2.89,-1.63)--(2.86,-1.86)--(2.80,-2.07)--(2.74,-2.27)--(2.65,-2.45)--(2.55,-2.62)--(2.43,-2.78)--(2.30,-2.92)--(2.15,-3.04);
\draw[plane] (-2.15,3.04)--(-2.03,3.11)--(-1.91,3.18)--(-1.77,3.23)--(-1.64,3.27)--(-1.50,3.31)--(-1.34,3.33)--(-1.19,3.34)--(-1.03,3.33)--(-0.87,3.32)--(-0.70,3.29)--(-0.55,3.26)--(-0.38,3.21)--(-0.21,3.15)--(-0.04,3.08)--(0.13,3.00)--(0.31,2.91)--(0.47,2.81)--(0.63,2.70)--(0.80,2.58)--(0.96,2.45)--(1.13,2.31)--(1.27,2.17)--(1.43,2.02)--(1.57,1.86)--(1.71,1.70)--(1.85,1.53)--(1.97,1.35)--(2.09,1.17)--(2.21,0.99)--(2.31,0.80)--(2.42,0.61)--(2.51,0.41);
\draw[plane] (3.10,1.99)--(3.08,2.07)--(3.04,2.14);
\draw[plane] (-3.04,-2.14)--(-3.01,-2.18)--(-2.97,-2.22)--(-2.87,-2.27)--(-2.75,-2.30)--(-2.60,-2.31)--(-2.45,-2.30)--(-2.26,-2.28)--(-2.03,-2.22)--(-1.81,-2.16)--(-1.54,-2.06)--(-1.28,-1.95)--(-0.98,-1.81)--(-0.75,-1.69)--(-0.50,-1.56)--(-0.23,-1.40)--(0.05,-1.23)--(0.34,-1.05)--(0.62,-0.85)--(0.90,-0.65)--(1.16,-0.45)--(1.41,-0.25)--(1.70,-0.00)--(1.91,0.20)--(2.14,0.42)--(2.33,0.62)--(2.52,0.84)--(2.69,1.05)--(2.82,1.24)--(2.93,1.41)--(3.01,1.58)--(3.07,1.73)--(3.10,1.87)--(3.10,1.99);
\draw[plane] (-1.55,0.80)--(-1.56,1.09)--(-1.57,1.36)--(-1.56,1.63)--(-1.55,1.88)--(-1.53,2.13)--(-1.50,2.36)--(-1.45,2.57)--(-1.40,2.77)--(-1.34,2.95)--(-1.27,3.12)--(-1.19,3.26)--(-1.11,3.38)--(-1.02,3.48)--(-0.92,3.56)--(-0.82,3.62)--(-0.71,3.65);
\draw[plane] (0.71,-3.65)--(0.62,-3.66)--(0.54,-3.66)--(0.45,-3.64)--(0.36,-3.62)--(0.27,-3.58)--(0.18,-3.52)--(0.09,-3.46)--(-0.00,-3.38)--(-0.09,-3.30)--(-0.18,-3.20)--(-0.36,-2.97)--(-0.54,-2.70)--(-0.70,-2.39)--(-0.86,-2.06)--(-1.01,-1.70)--(-1.14,-1.30)--(-1.26,-0.90)--(-1.36,-0.48)--(-1.44,-0.05)--(-1.50,0.38)--(-1.55,0.80);
\draw[plane] (1.52,1.75)--(1.15,1.53)--(0.76,1.27)--(0.35,1.00)--(-0.06,0.70)--(-0.48,0.39)--(-0.88,0.07)--(-1.27,-0.25)--(-1.63,-0.56)--(-1.96,-0.87)--(-2.25,-1.16)--(-2.50,-1.42)--(-2.71,-1.66)--(-2.85,-1.87)--(-2.95,-2.04)--(-2.97,-2.10)--(-2.98,-2.16)--(-2.98,-2.21)--(-2.96,-2.25);
\draw[plane] (2.96,2.25)--(2.94,2.27)--(2.90,2.29)--(2.86,2.30)--(2.80,2.30)--(2.67,2.28)--(2.50,2.23)--(2.30,2.15)--(2.06,2.04)--(1.80,1.91)--(1.52,1.75);
\draw[plane] (2.40,-0.07)--(2.23,-0.47)--(2.04,-0.86)--(1.82,-1.24)--(1.57,-1.61)--(1.30,-1.95)--(1.02,-2.26)--(0.87,-2.40)--(0.71,-2.54)--(0.56,-2.67)--(0.40,-2.78)--(0.25,-2.89)--(0.08,-2.99)--(-0.07,-3.08)--(-0.23,-3.16)--(-0.39,-3.22)--(-0.54,-3.28)--(-0.70,-3.32)--(-0.85,-3.35)--(-1.00,-3.37)--(-1.15,-3.38)--(-1.29,-3.38)--(-1.43,-3.36)--(-1.56,-3.34)--(-1.69,-3.30)--(-1.81,-3.25)--(-1.92,-3.19);
\draw[plane] (1.92,3.19)--(2.06,3.09)--(2.19,2.97)--(2.31,2.83)--(2.41,2.68)--(2.49,2.51)--(2.56,2.33)--(2.62,2.13)--(2.66,1.92)--(2.68,1.70)--(2.69,1.47)--(2.68,1.23)--(2.66,0.97)--(2.61,0.72)--(2.56,0.46)--(2.48,0.20)--(2.40,-0.07);
\draw[arc] (1.66,-1.21)--(1.11,-1.14)--(0.53,-1.05)--(-0.08,-0.92)--(-0.68,-0.77)--(-1.25,-0.60)--(-1.80,-0.41)--(-2.30,-0.20)--(-2.73,-0.00);
\draw[arc] (3.62,-0.87)--(3.59,-0.93)--(3.56,-0.98)--(3.51,-1.03)--(3.44,-1.07)--(3.36,-1.11)--(3.27,-1.14)--(3.04,-1.20)--(2.76,-1.23)--(2.43,-1.25)--(2.07,-1.24)--(1.66,-1.21);
\draw[arc] (-0.52,-0.72)--(-1.14,-0.56)--(-1.73,-0.39)--(-2.26,-0.20)--(-2.50,-0.10)--(-2.73,-0.00);
\draw[arc] (3.64,-0.78)--(3.62,-0.82)--(3.60,-0.86)--(3.56,-0.90)--(3.52,-0.93)--(3.40,-0.99)--(3.25,-1.04)--(3.07,-1.08)--(2.85,-1.11)--(2.60,-1.12)--(2.31,-1.12)--(2.01,-1.11)--(1.69,-1.09)--(1.34,-1.05)--(0.98,-1.01)--(0.61,-0.95)--(0.24,-0.89)--(-0.15,-0.81)--(-0.52,-0.72);
\draw[arc] (3.22,0.85)--(3.27,1.02)--(3.30,1.19)--(3.30,1.37)--(3.28,1.55)--(3.24,1.73)--(3.17,1.91)--(3.07,2.09)--(2.96,2.25);
\draw[arc] (-2.96,-2.25)--(-2.84,-2.40)--(-2.70,-2.54)--(-2.55,-2.67)--(-2.38,-2.79)--(-2.21,-2.89)--(-2.02,-2.99)--(-1.82,-3.08)--(-1.59,-3.16)--(-1.37,-3.23)--(-1.12,-3.28)--(-0.90,-3.32)--(-0.67,-3.34)--(-0.41,-3.36)--(-0.21,-3.36)--(0.08,-3.35)--(0.30,-3.32)--(0.60,-3.28)--(0.83,-3.23)--(1.06,-3.17)--(1.29,-3.10)--(1.52,-3.02)--(1.74,-2.93)--(1.96,-2.82)--(2.23,-2.67)--(2.42,-2.55)--(2.60,-2.43)--(2.76,-2.30)--(2.96,-2.12)--(3.09,-1.98)--(3.23,-1.79)--(3.33,-1.65)--(3.42,-1.47);
\draw[arc] (-2.73,-0.00)--(-2.55,-0.09)--(-2.42,-0.14)--(-2.21,-0.22)--(-2.00,-0.29)--(-1.78,-0.34)--(-1.56,-0.39)--(-1.34,-0.43)--(-1.06,-0.48)--(-0.59,-0.52)--(-0.34,-0.53)--(-0.05,-0.54)--(0.21,-0.53)--(0.45,-0.52)--(0.70,-0.49)--(0.92,-0.47)--(1.35,-0.39)--(1.56,-0.34)--(1.76,-0.28)--(1.95,-0.22)--(2.12,-0.15)--(2.28,-0.07)--(2.43,0.01)--(2.58,0.10)--(2.70,0.19)--(2.82,0.29)--(2.93,0.39)--(3.02,0.50)--(3.10,0.61)--(3.16,0.73)--(3.22,0.85);
\draw[arc] (-1.34,-0.40)--(-1.72,-0.30)--(-2.09,-0.21)--(-2.42,-0.10)--(-2.73,-0.00);
\draw[arc] (3.67,-0.62)--(3.66,-0.65)--(3.63,-0.69)--(3.59,-0.72)--(3.54,-0.75)--(3.40,-0.80)--(3.21,-0.84)--(2.96,-0.87)--(2.69,-0.89)--(2.37,-0.89)--(2.02,-0.88)--(1.64,-0.86)--(1.24,-0.83)--(0.82,-0.78)--(0.38,-0.72)--(-0.06,-0.65)--(-0.49,-0.58)--(-0.92,-0.49)--(-1.34,-0.40);
\draw[arc] (-1.98,-0.00)--(-1.96,-0.37)--(-1.91,-0.74)--(-1.85,-1.10)--(-1.77,-1.45)--(-1.68,-1.78)--(-1.56,-2.10)--(-1.43,-2.39)--(-1.29,-2.66)--(-1.14,-2.91)--(-0.97,-3.12)--(-0.79,-3.31)--(-0.61,-3.46)--(-0.51,-3.52)--(-0.41,-3.58)--(-0.32,-3.62)--(-0.22,-3.66)--(-0.12,-3.69)--(-0.02,-3.71)--(0.08,-3.72)--(0.18,-3.72);
\draw[arc] (-2.08,-0.36)--(-2.30,-0.76)--(-2.39,-0.95)--(-2.47,-1.14)--(-2.54,-1.33)--(-2.60,-1.51)--(-2.65,-1.68)--(-2.68,-1.84)--(-2.70,-2.00)--(-2.71,-2.14)--(-2.70,-2.28)--(-2.68,-2.40)--(-2.65,-2.51)--(-2.61,-2.61)--(-2.55,-2.70)--(-2.48,-2.77);
\draw[arc] (-1.85,-0.00)--(-2.08,-0.36);
\draw[arc] (-0.97,-0.00)--(-1.38,-0.46)--(-1.76,-0.91)--(-2.08,-1.33)--(-2.34,-1.71)--(-2.45,-1.88)--(-2.53,-2.04)--(-2.60,-2.18)--(-2.64,-2.30)--(-2.67,-2.41)--(-2.68,-2.50)--(-2.67,-2.57)--(-2.63,-2.63);
\draw[arc] (-2.12,-0.81)--(-1.84,-0.41)--(-1.52,-0.00);
\draw[arc] (-2.60,-2.66)--(-2.64,-2.61)--(-2.68,-2.55)--(-2.70,-2.47)--(-2.72,-2.39)--(-2.72,-2.30)--(-2.72,-2.20)--(-2.70,-2.09)--(-2.67,-1.97)--(-2.59,-1.72)--(-2.47,-1.44)--(-2.31,-1.13)--(-2.12,-0.81);
\draw[arc] (-2.69,-1.93)--(-2.73,-2.03)--(-2.76,-2.13)--(-2.78,-2.22)--(-2.79,-2.30)--(-2.79,-2.37)--(-2.77,-2.44)--(-2.74,-2.50)--(-2.70,-2.56);
\draw[arc] (-0.97,-0.00)--(-1.25,-0.24)--(-1.54,-0.50)--(-1.81,-0.76)--(-2.04,-1.01)--(-2.25,-1.26)--(-2.43,-1.50)--(-2.58,-1.72)--(-2.69,-1.93);
\draw[arc] (-3.09,-2.08)--(-3.10,-2.03)--(-3.09,-1.97)--(-3.07,-1.90)--(-3.01,-1.81)--(-2.95,-1.72)--(-2.86,-1.61)--(-2.61,-1.35)--(-2.27,-1.03)--(-1.87,-0.69)--(-1.44,-0.35)--(-0.97,-0.00);
\draw[arc] (0.71,-3.65)--(0.63,-3.66)--(0.56,-3.66)--(0.48,-3.65)--(0.40,-3.63)--(0.33,-3.60)--(0.25,-3.56)--(0.09,-3.46)--(-0.08,-3.31)--(-0.24,-3.13)--(-0.39,-2.93)--(-0.54,-2.69)--(-0.69,-2.42)--(-0.83,-2.13)--(-0.96,-1.81)--(-1.09,-1.47)--(-1.20,-1.12)--(-1.29,-0.75)--(-1.38,-0.38)--(-1.45,-0.00);
\draw[arc] (-0.97,-0.00)--(-1.43,-0.39)--(-1.86,-0.77)--(-2.23,-1.13)--(-2.53,-1.45)--(-2.76,-1.73)--(-2.85,-1.86)--(-2.91,-1.96)--(-2.96,-2.06)--(-2.98,-2.14)--(-2.98,-2.20)--(-2.96,-2.25);
\draw[ray] (0,0)--(-3.72,0); \draw[ray,densely dotted,line width=.5pt] (0,0)--(3.72,0);
\fill[ink] (0,0) circle[radius=.07];
\fill[gold] (-2.73,0.00) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-2.86,0.20) {1};
\fill[gold] (2.90,-1.22) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (3.14,-1.24) {2};
\fill[gold] (-1.39,2.81) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-1.59,2.97) {3};
\fill[gold] (-0.76,-3.34) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-0.74,-3.59) {4};
\fill[gold] (2.05,2.76) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (1.88,2.56) {5};
\fill[gold] (-2.71,-2.14) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-2.51,-2.21) {6};
\fill[gold] (3.07,2.10) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (3.27,2.27) {7};
\fill[gold] (-0.97,0.00) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-0.93,0.22) {8};
\node[plus] at (2.90,-1.22) {};
\node[plus] at (1.24,-1.16) {};
\node[plus] at (2.26,-1.12) {};
\node[plus] at (2.87,0.33) {};
\node[minus] at (2.21,-1.24) {};
\node[plus] at (-0.28,-0.87) {};
\node[plus] at (1.94,-0.88) {};
\node[minus] at (1.58,-1.20) {};
\node[minus] at (1.20,-0.42) {};
\node[minus] at (1.30,-1.05) {};
\node[plus] at (1.64,-0.32) {};
\node[plus] at (0.23,-0.53) {};
\node[minus] at (2.42,0.00) {};
\node[minus] at (0.03,-0.67) {};
\node[plus] at (-0.76,-3.34) {};
\node[plus] at (-1.70,-1.71) {};
\node[plus] at (-0.97,-1.80) {};
\node[minus] at (-1.57,-2.07) {};
\node[minus] at (-1.11,-1.39) {};
\node[plus] at (-2.71,-2.14) {};
\end{scope}
\begin{scope}[shift={(8.16,0)}]
\draw[dim!60,line width=.5pt] (0,0) circle[radius=3.72];
\draw[plane] (1.66,-1.21)--(1.23,-1.16)--(0.77,-1.09)--(0.30,-1.00)--(-0.18,-0.90)--(-0.65,-0.78)--(-1.12,-0.64)--(-1.56,-0.49)--(-1.97,-0.34)--(-2.36,-0.18)--(-2.70,-0.01)--(-2.99,0.15)--(-3.23,0.31)--(-3.42,0.46)--(-3.49,0.54)--(-3.55,0.61)--(-3.59,0.68)--(-3.61,0.75)--(-3.62,0.81)--(-3.62,0.87);
\draw[plane] (3.62,-0.87)--(3.59,-0.93)--(3.56,-0.98)--(3.51,-1.03)--(3.44,-1.07)--(3.36,-1.11)--(3.27,-1.14)--(3.04,-1.20)--(2.76,-1.23)--(2.43,-1.25)--(2.07,-1.24)--(1.66,-1.21);
\draw[plane] (2.07,0.38)--(1.80,0.71)--(1.50,1.04)--(1.19,1.35)--(0.85,1.64)--(0.50,1.91)--(0.15,2.15)--(-0.21,2.36)--(-0.56,2.54)--(-0.91,2.68)--(-1.07,2.73)--(-1.24,2.78)--(-1.40,2.81)--(-1.55,2.84)--(-1.70,2.85)--(-1.84,2.86)--(-1.98,2.86)--(-2.11,2.84)--(-2.23,2.82)--(-2.35,2.78)--(-2.45,2.74)--(-2.55,2.68)--(-2.64,2.61)--(-2.72,2.54);
\draw[plane] (2.72,-2.54)--(2.80,-2.43)--(2.87,-2.31)--(2.93,-2.17)--(2.96,-2.03)--(2.98,-1.86)--(2.98,-1.69)--(2.96,-1.51)--(2.93,-1.32)--(2.88,-1.12)--(2.81,-0.92)--(2.72,-0.71)--(2.62,-0.50)--(2.51,-0.28)--(2.37,-0.06)--(2.23,0.16)--(2.07,0.38);
\draw[plane] (2.58,1.03)--(2.56,1.27)--(2.52,1.50)--(2.47,1.73)--(2.42,1.95)--(2.35,2.16)--(2.26,2.36)--(2.17,2.55)--(2.07,2.73)--(1.96,2.89)--(1.83,3.04)--(1.70,3.17)--(1.56,3.29)--(1.42,3.39)--(1.26,3.48)--(1.10,3.55)--(0.93,3.60);
\draw[plane] (-0.93,-3.60)--(-0.78,-3.63)--(-0.62,-3.65)--(-0.46,-3.65)--(-0.29,-3.64)--(-0.13,-3.62)--(0.03,-3.58)--(0.19,-3.52)--(0.35,-3.45)--(0.52,-3.37)--(0.68,-3.27)--(0.84,-3.16)--(0.99,-3.04)--(1.14,-2.90)--(1.28,-2.76)--(1.42,-2.60)--(1.56,-2.43)--(1.68,-2.26)--(1.80,-2.07)--(1.92,-1.87)--(2.03,-1.67)--(2.12,-1.47)--(2.21,-1.25)--(2.29,-1.03)--(2.37,-0.80)--(2.43,-0.57)--(2.48,-0.34)--(2.52,-0.11)--(2.55,0.12)--(2.57,0.35)--(2.59,0.57)--(2.59,0.80)--(2.58,1.03);
\draw[plane] (3.14,1.93)--(3.09,2.06)--(3.01,2.19);
\draw[plane] (-3.01,-2.19)--(-2.95,-2.26)--(-2.89,-2.33)--(-2.74,-2.44)--(-2.57,-2.54)--(-2.38,-2.61)--(-2.17,-2.66)--(-1.94,-2.68)--(-1.67,-2.68)--(-1.43,-2.66)--(-1.13,-2.61)--(-0.86,-2.55)--(-0.55,-2.45)--(-0.32,-2.37)--(0.06,-2.20)--(0.32,-2.07)--(0.60,-1.91)--(0.87,-1.74)--(1.14,-1.55)--(1.40,-1.36)--(1.64,-1.16)--(1.96,-0.85)--(2.15,-0.66)--(2.38,-0.39)--(2.57,-0.14)--(2.76,0.15)--(2.90,0.39)--(3.01,0.63)--(3.11,0.89)--(3.17,1.12)--(3.21,1.34)--(3.21,1.55)--(3.19,1.75)--(3.14,1.93);
\draw[plane] (2.07,1.13)--(1.97,0.69)--(1.85,0.24)--(1.69,-0.20)--(1.50,-0.65)--(1.28,-1.10)--(1.04,-1.51)--(0.78,-1.91)--(0.51,-2.27)--(0.37,-2.44)--(0.23,-2.59)--(0.09,-2.73)--(-0.05,-2.87)--(-0.20,-2.99)--(-0.33,-3.09)--(-0.47,-3.18)--(-0.61,-3.26)--(-0.74,-3.33)--(-0.88,-3.38)--(-1.00,-3.42)--(-1.13,-3.44)--(-1.24,-3.44)--(-1.36,-3.44)--(-1.46,-3.41)--(-1.57,-3.37);
\draw[plane] (1.57,3.37)--(1.66,3.32)--(1.74,3.26)--(1.82,3.18)--(1.89,3.09)--(1.95,2.98)--(2.01,2.86)--(2.06,2.73)--(2.09,2.59)--(2.12,2.44)--(2.14,2.28)--(2.15,2.10)--(2.15,1.92)--(2.15,1.74)--(2.13,1.54)--(2.07,1.13);
\draw[plane] (-0.52,-0.72)--(-1.17,-0.56)--(-1.78,-0.37)--(-2.07,-0.27)--(-2.34,-0.17)--(-2.58,-0.06)--(-2.81,0.04)--(-3.01,0.14)--(-3.19,0.24)--(-3.34,0.35)--(-3.46,0.44)--(-3.55,0.53)--(-3.61,0.62)--(-3.64,0.70)--(-3.64,0.78);
\draw[plane] (3.64,-0.78)--(3.62,-0.82)--(3.60,-0.86)--(3.56,-0.90)--(3.52,-0.93)--(3.40,-0.99)--(3.25,-1.04)--(3.07,-1.08)--(2.85,-1.11)--(2.60,-1.12)--(2.31,-1.12)--(2.01,-1.11)--(1.69,-1.09)--(1.34,-1.05)--(0.98,-1.01)--(0.61,-0.95)--(0.24,-0.89)--(-0.15,-0.81)--(-0.52,-0.72);
\draw[plane] (3.22,0.85)--(3.27,1.02)--(3.30,1.19)--(3.30,1.37)--(3.28,1.55)--(3.24,1.73)--(3.17,1.91)--(3.07,2.09)--(2.96,2.25);
\draw[plane] (-2.96,-2.25)--(-2.84,-2.40)--(-2.70,-2.54)--(-2.55,-2.67)--(-2.38,-2.79)--(-2.21,-2.89)--(-2.02,-2.99)--(-1.82,-3.08)--(-1.59,-3.16)--(-1.37,-3.23)--(-1.12,-3.28)--(-0.90,-3.32)--(-0.67,-3.34)--(-0.41,-3.36)--(-0.21,-3.36)--(0.08,-3.35)--(0.30,-3.32)--(0.60,-3.28)--(0.83,-3.23)--(1.06,-3.17)--(1.29,-3.10)--(1.52,-3.02)--(1.74,-2.93)--(1.96,-2.82)--(2.23,-2.67)--(2.42,-2.55)--(2.60,-2.43)--(2.76,-2.30)--(2.96,-2.12)--(3.09,-1.98)--(3.23,-1.79)--(3.33,-1.65)--(3.42,-1.47);
\draw[plane] (-3.42,1.47)--(-3.46,1.37)--(-3.48,1.28)--(-3.50,1.18)--(-3.51,1.09)--(-3.51,1.00)--(-3.51,0.91)--(-3.48,0.78)--(-3.45,0.69)--(-3.40,0.60)--(-3.32,0.48)--(-3.22,0.36)--(-3.14,0.28)--(-3.05,0.21)--(-2.90,0.10)--(-2.67,-0.03)--(-2.42,-0.14)--(-2.14,-0.24)--(-1.85,-0.33)--(-1.49,-0.41)--(-1.13,-0.47)--(-0.79,-0.51)--(-0.40,-0.53)--(-0.05,-0.54)--(0.31,-0.53)--(0.62,-0.50)--(0.96,-0.46)--(1.27,-0.41)--(1.56,-0.34)--(1.84,-0.25)--(2.09,-0.16)--(2.33,-0.05)--(2.54,0.07)--(2.73,0.21)--(2.89,0.35)--(3.03,0.51)--(3.14,0.67)--(3.22,0.85);
\draw[plane] (3.07,2.08)--(3.06,2.01)--(3.03,1.92)--(2.97,1.82)--(2.88,1.70)--(2.76,1.56)--(2.63,1.41)--(2.29,1.08)--(1.85,0.70)--(1.33,0.27)--(0.82,-0.11)--(0.24,-0.52)--(-0.35,-0.92)--(-0.98,-1.30)--(-1.48,-1.59)--(-1.98,-1.85)--(-2.19,-1.95)--(-2.39,-2.04)--(-2.56,-2.10)--(-2.71,-2.14)--(-2.84,-2.17)--(-2.94,-2.17)--(-3.01,-2.16)--(-3.04,-2.14)--(-3.05,-2.12);
\draw[plane] (3.05,2.12)--(3.07,2.08);
\draw[plane] (-1.34,-0.40)--(-1.85,-0.27)--(-2.31,-0.14)--(-2.72,-0.00)--(-3.06,0.13)--(-3.34,0.27)--(-3.44,0.33)--(-3.53,0.39)--(-3.60,0.46)--(-3.64,0.51)--(-3.67,0.57)--(-3.67,0.62);
\draw[plane] (3.67,-0.62)--(3.66,-0.65)--(3.63,-0.69)--(3.59,-0.72)--(3.54,-0.75)--(3.40,-0.80)--(3.21,-0.84)--(2.96,-0.87)--(2.69,-0.89)--(2.37,-0.89)--(2.02,-0.88)--(1.64,-0.86)--(1.24,-0.83)--(0.82,-0.78)--(0.38,-0.72)--(-0.06,-0.65)--(-0.49,-0.58)--(-0.92,-0.49)--(-1.34,-0.40);
\draw[plane] (-1.98,0.18)--(-1.97,-0.19)--(-1.94,-0.57)--(-1.88,-0.95)--(-1.81,-1.31)--(-1.71,-1.66)--(-1.60,-1.99)--(-1.47,-2.31)--(-1.33,-2.59)--(-1.17,-2.85)--(-1.00,-3.08)--(-0.82,-3.28)--(-0.63,-3.44)--(-0.53,-3.51)--(-0.43,-3.57)--(-0.33,-3.62)--(-0.23,-3.66)--(-0.13,-3.69)--(-0.03,-3.71)--(0.07,-3.72)--(0.18,-3.72);
\draw[plane] (-0.18,3.72)--(-0.27,3.71)--(-0.36,3.69)--(-0.54,3.63)--(-0.72,3.54)--(-0.89,3.42)--(-1.05,3.27)--(-1.20,3.09)--(-1.34,2.89)--(-1.47,2.66)--(-1.59,2.41)--(-1.69,2.14)--(-1.78,1.85)--(-1.85,1.53)--(-1.91,1.20)--(-1.95,0.87)--(-1.98,0.53)--(-1.98,0.18);
\draw[plane] (-2.08,-0.36)--(-2.30,-0.76)--(-2.39,-0.95)--(-2.47,-1.14)--(-2.54,-1.33)--(-2.60,-1.51)--(-2.65,-1.68)--(-2.68,-1.84)--(-2.70,-2.00)--(-2.71,-2.14)--(-2.70,-2.28)--(-2.68,-2.40)--(-2.65,-2.51)--(-2.61,-2.61)--(-2.55,-2.70)--(-2.48,-2.77);
\draw[plane] (2.48,2.77)--(2.40,2.83)--(2.32,2.87)--(2.23,2.91)--(2.12,2.93)--(2.01,2.94)--(1.90,2.94)--(1.77,2.92)--(1.64,2.90)--(1.50,2.86)--(1.35,2.81)--(1.21,2.76)--(1.04,2.68)--(0.71,2.50)--(0.38,2.29)--(0.04,2.04)--(-0.31,1.75)--(-0.64,1.44)--(-0.98,1.10)--(-1.29,0.74)--(-1.58,0.38)--(-1.84,0.01)--(-2.08,-0.36);
\draw[plane] (0.22,1.16)--(-0.09,0.88)--(-0.40,0.59)--(-0.70,0.28)--(-0.99,-0.02)--(-1.27,-0.33)--(-1.53,-0.63)--(-1.77,-0.92)--(-1.99,-1.20)--(-2.19,-1.48)--(-2.35,-1.72)--(-2.48,-1.94)--(-2.58,-2.14)--(-2.64,-2.30)--(-2.68,-2.45)--(-2.68,-2.50)--(-2.67,-2.55)--(-2.66,-2.59)--(-2.63,-2.63);
\draw[plane] (2.63,2.63)--(2.59,2.66)--(2.52,2.67)--(2.43,2.67)--(2.34,2.64)--(2.22,2.61)--(2.09,2.55)--(1.95,2.47)--(1.79,2.38)--(1.45,2.16)--(1.06,1.87)--(0.65,1.54)--(0.22,1.16);
\draw[plane] (-2.12,-0.81)--(-1.86,-0.45)--(-1.58,-0.07)--(-1.27,0.30)--(-0.94,0.67)--(-0.59,1.02)--(-0.23,1.36)--(0.14,1.67)--(0.51,1.96)--(0.86,2.20)--(1.20,2.41)--(1.52,2.58)--(1.67,2.64)--(1.81,2.69)--(1.94,2.73)--(2.07,2.76)--(2.18,2.78)--(2.29,2.78)--(2.38,2.77)--(2.46,2.75)--(2.54,2.71)--(2.60,2.66);
\draw[plane] (-2.60,-2.66)--(-2.64,-2.61)--(-2.68,-2.55)--(-2.70,-2.47)--(-2.72,-2.39)--(-2.72,-2.30)--(-2.72,-2.20)--(-2.70,-2.09)--(-2.67,-1.97)--(-2.59,-1.72)--(-2.47,-1.44)--(-2.31,-1.13)--(-2.12,-0.81);
\draw[plane] (1.82,0.31)--(2.00,0.11)--(2.17,-0.09)--(2.33,-0.28)--(2.48,-0.48)--(2.61,-0.67)--(2.72,-0.86)--(2.82,-1.04)--(2.90,-1.22)--(2.97,-1.39)--(3.02,-1.55)--(3.05,-1.71)--(3.06,-1.85)--(3.05,-1.98)--(3.03,-2.10)--(2.98,-2.21)--(2.92,-2.30);
\draw[plane] (-2.92,2.30)--(-2.86,2.36)--(-2.80,2.42)--(-2.72,2.47)--(-2.63,2.50)--(-2.54,2.53)--(-2.43,2.55)--(-2.31,2.57)--(-2.19,2.57)--(-2.05,2.56)--(-1.92,2.54)--(-1.62,2.48)--(-1.30,2.39)--(-0.96,2.26)--(-0.61,2.10)--(-0.25,1.91)--(0.11,1.69)--(0.48,1.45)--(0.84,1.18)--(1.19,0.90)--(1.51,0.61)--(1.82,0.31);
\draw[plane] (-2.69,-1.93)--(-2.73,-2.03)--(-2.76,-2.13)--(-2.78,-2.22)--(-2.79,-2.30)--(-2.79,-2.37)--(-2.77,-2.44)--(-2.74,-2.50)--(-2.70,-2.56);
\draw[plane] (2.70,2.56)--(2.65,2.60)--(2.58,2.64)--(2.51,2.67)--(2.42,2.70)--(2.22,2.74)--(1.69,2.80)--(1.41,2.85)--(1.09,2.93)--(0.14,3.21)--(-0.16,3.28)--(-0.53,3.35)--(-1.01,3.37)--(-1.58,3.29)--(-2.18,3.01);
\draw[plane] (2.18,-3.01)--(2.68,-2.45)--(2.90,-1.72)--(2.88,-1.03)--(2.74,-0.47)--(2.56,-0.05)--(2.39,0.25)--(2.22,0.47)--(2.08,0.63)--(1.94,0.75)--(1.82,0.84)--(1.71,0.91)--(1.60,0.96)--(1.51,0.99)--(1.42,1.02)--(1.25,1.05)--(1.17,1.05)--(1.02,1.04)--(0.81,1.01)--(0.68,0.97)--(0.56,0.93)--(0.27,0.81)--(0.00,0.67)--(-0.28,0.50)--(-0.58,0.30)--(-0.93,0.03)--(-1.25,-0.24)--(-1.57,-0.53)--(-1.88,-0.84)--(-2.15,-1.14)--(-2.37,-1.42)--(-2.56,-1.69)--(-2.63,-1.81)--(-2.69,-1.93);
\draw[plane] (3.02,2.12)--(3.06,2.10)--(3.09,2.08);
\draw[plane] (-3.09,-2.08)--(-3.10,-2.05)--(-3.10,-2.02)--(-3.09,-1.95)--(-3.05,-1.86)--(-2.98,-1.75)--(-2.88,-1.63)--(-2.76,-1.50)--(-2.61,-1.35)--(-2.44,-1.18)--(-2.05,-0.84)--(-1.56,-0.44)--(-1.04,-0.06)--(-0.45,0.36)--(0.16,0.76)--(0.72,1.11)--(1.18,1.38)--(1.71,1.67)--(2.15,1.88)--(2.35,1.97)--(2.54,2.03)--(2.70,2.08)--(2.83,2.12)--(2.93,2.13)--(3.02,2.12);
\draw[plane] (2.51,0.41)--(2.61,0.15)--(2.71,-0.11)--(2.78,-0.38)--(2.84,-0.64)--(2.88,-0.90)--(2.90,-1.15)--(2.90,-1.39)--(2.89,-1.63)--(2.86,-1.86)--(2.80,-2.07)--(2.74,-2.27)--(2.65,-2.45)--(2.55,-2.62)--(2.43,-2.78)--(2.30,-2.92)--(2.15,-3.04);
\draw[plane] (-2.15,3.04)--(-2.03,3.11)--(-1.91,3.18)--(-1.77,3.23)--(-1.64,3.27)--(-1.50,3.31)--(-1.34,3.33)--(-1.19,3.34)--(-1.03,3.33)--(-0.87,3.32)--(-0.70,3.29)--(-0.55,3.26)--(-0.38,3.21)--(-0.21,3.15)--(-0.04,3.08)--(0.13,3.00)--(0.31,2.91)--(0.47,2.81)--(0.63,2.70)--(0.80,2.58)--(0.96,2.45)--(1.13,2.31)--(1.27,2.17)--(1.43,2.02)--(1.57,1.86)--(1.71,1.70)--(1.85,1.53)--(1.97,1.35)--(2.09,1.17)--(2.21,0.99)--(2.31,0.80)--(2.42,0.61)--(2.51,0.41);
\draw[plane] (3.10,1.99)--(3.08,2.07)--(3.04,2.14);
\draw[plane] (-3.04,-2.14)--(-3.01,-2.18)--(-2.97,-2.22)--(-2.87,-2.27)--(-2.75,-2.30)--(-2.60,-2.31)--(-2.45,-2.30)--(-2.26,-2.28)--(-2.03,-2.22)--(-1.81,-2.16)--(-1.54,-2.06)--(-1.28,-1.95)--(-0.98,-1.81)--(-0.75,-1.69)--(-0.50,-1.56)--(-0.23,-1.40)--(0.05,-1.23)--(0.34,-1.05)--(0.62,-0.85)--(0.90,-0.65)--(1.16,-0.45)--(1.41,-0.25)--(1.70,-0.00)--(1.91,0.20)--(2.14,0.42)--(2.33,0.62)--(2.52,0.84)--(2.69,1.05)--(2.82,1.24)--(2.93,1.41)--(3.01,1.58)--(3.07,1.73)--(3.10,1.87)--(3.10,1.99);
\draw[plane] (-1.55,0.80)--(-1.56,1.09)--(-1.57,1.36)--(-1.56,1.63)--(-1.55,1.88)--(-1.53,2.13)--(-1.50,2.36)--(-1.45,2.57)--(-1.40,2.77)--(-1.34,2.95)--(-1.27,3.12)--(-1.19,3.26)--(-1.11,3.38)--(-1.02,3.48)--(-0.92,3.56)--(-0.82,3.62)--(-0.71,3.65);
\draw[plane] (0.71,-3.65)--(0.62,-3.66)--(0.54,-3.66)--(0.45,-3.64)--(0.36,-3.62)--(0.27,-3.58)--(0.18,-3.52)--(0.09,-3.46)--(-0.00,-3.38)--(-0.09,-3.30)--(-0.18,-3.20)--(-0.36,-2.97)--(-0.54,-2.70)--(-0.70,-2.39)--(-0.86,-2.06)--(-1.01,-1.70)--(-1.14,-1.30)--(-1.26,-0.90)--(-1.36,-0.48)--(-1.44,-0.05)--(-1.50,0.38)--(-1.55,0.80);
\draw[plane] (1.52,1.75)--(1.15,1.53)--(0.76,1.27)--(0.35,1.00)--(-0.06,0.70)--(-0.48,0.39)--(-0.88,0.07)--(-1.27,-0.25)--(-1.63,-0.56)--(-1.96,-0.87)--(-2.25,-1.16)--(-2.50,-1.42)--(-2.71,-1.66)--(-2.85,-1.87)--(-2.95,-2.04)--(-2.97,-2.10)--(-2.98,-2.16)--(-2.98,-2.21)--(-2.96,-2.25);
\draw[plane] (2.96,2.25)--(2.94,2.27)--(2.90,2.29)--(2.86,2.30)--(2.80,2.30)--(2.67,2.28)--(2.50,2.23)--(2.30,2.15)--(2.06,2.04)--(1.80,1.91)--(1.52,1.75);
\draw[plane] (2.40,-0.07)--(2.23,-0.47)--(2.04,-0.86)--(1.82,-1.24)--(1.57,-1.61)--(1.30,-1.95)--(1.02,-2.26)--(0.87,-2.40)--(0.71,-2.54)--(0.56,-2.67)--(0.40,-2.78)--(0.25,-2.89)--(0.08,-2.99)--(-0.07,-3.08)--(-0.23,-3.16)--(-0.39,-3.22)--(-0.54,-3.28)--(-0.70,-3.32)--(-0.85,-3.35)--(-1.00,-3.37)--(-1.15,-3.38)--(-1.29,-3.38)--(-1.43,-3.36)--(-1.56,-3.34)--(-1.69,-3.30)--(-1.81,-3.25)--(-1.92,-3.19);
\draw[plane] (1.92,3.19)--(2.06,3.09)--(2.19,2.97)--(2.31,2.83)--(2.41,2.68)--(2.49,2.51)--(2.56,2.33)--(2.62,2.13)--(2.66,1.92)--(2.68,1.70)--(2.69,1.47)--(2.68,1.23)--(2.66,0.97)--(2.61,0.72)--(2.56,0.46)--(2.48,0.20)--(2.40,-0.07);
\draw[arc] (2.07,0.38)--(1.80,0.71)--(1.50,1.04)--(1.19,1.35)--(0.85,1.64)--(0.50,1.91)--(0.15,2.15)--(-0.21,2.36)--(-0.56,2.54)--(-0.91,2.68)--(-1.07,2.73)--(-1.24,2.78)--(-1.40,2.81)--(-1.55,2.84)--(-1.70,2.85)--(-1.84,2.86)--(-1.98,2.86)--(-2.11,2.84)--(-2.23,2.82)--(-2.35,2.78)--(-2.45,2.74)--(-2.55,2.68)--(-2.64,2.61)--(-2.72,2.54);
\draw[arc] (2.34,0.00)--(2.21,0.19)--(2.07,0.38);
\draw[arc] (2.58,1.03)--(2.56,1.27)--(2.52,1.50)--(2.47,1.73)--(2.42,1.95)--(2.35,2.16)--(2.26,2.36)--(2.17,2.55)--(2.07,2.73)--(1.96,2.89)--(1.83,3.04)--(1.70,3.17)--(1.56,3.29)--(1.42,3.39)--(1.26,3.48)--(1.10,3.55)--(0.93,3.60);
\draw[arc] (2.54,0.00)--(2.57,0.26)--(2.58,0.52)--(2.59,0.77)--(2.58,1.03);
\draw[arc] (3.14,1.93)--(3.09,2.06)--(3.01,2.19);
\draw[arc] (2.67,0.00)--(2.84,0.27)--(2.97,0.54)--(3.08,0.79)--(3.16,1.05)--(3.20,1.30)--(3.21,1.52)--(3.21,1.63)--(3.20,1.73)--(3.17,1.83)--(3.14,1.93);
\draw[arc] (2.07,1.13)--(2.02,0.86)--(1.95,0.58)--(1.86,0.29)--(1.76,0.00);
\draw[arc] (1.57,3.37)--(1.66,3.32)--(1.74,3.26)--(1.82,3.18)--(1.89,3.09)--(1.95,2.98)--(2.01,2.86)--(2.06,2.73)--(2.09,2.59)--(2.12,2.44)--(2.14,2.28)--(2.15,2.10)--(2.15,1.92)--(2.15,1.74)--(2.13,1.54)--(2.07,1.13);
\draw[arc] (3.22,0.85)--(3.27,1.02)--(3.30,1.19)--(3.30,1.37)--(3.28,1.55)--(3.24,1.73)--(3.17,1.91)--(3.07,2.09)--(2.96,2.25);
\draw[arc] (2.42,0.00)--(2.56,0.09)--(2.69,0.18)--(2.81,0.28)--(2.92,0.38)--(3.01,0.49)--(3.10,0.61)--(3.16,0.73)--(3.22,0.85);
\draw[arc] (3.07,2.08)--(3.07,2.02)--(3.04,1.95)--(3.00,1.87)--(2.94,1.77)--(2.76,1.56)--(2.51,1.29)--(2.22,1.02)--(1.85,0.70)--(1.40,0.33)--(0.97,0.00);
\draw[arc] (3.05,2.12)--(3.07,2.08);
\draw[arc] (1.82,0.31)--(2.10,0.00);
\draw[arc] (-2.92,2.30)--(-2.86,2.36)--(-2.80,2.42)--(-2.72,2.47)--(-2.63,2.50)--(-2.54,2.53)--(-2.43,2.55)--(-2.31,2.57)--(-2.19,2.57)--(-2.05,2.56)--(-1.92,2.54)--(-1.62,2.48)--(-1.30,2.39)--(-0.96,2.26)--(-0.61,2.10)--(-0.25,1.91)--(0.11,1.69)--(0.48,1.45)--(0.84,1.18)--(1.19,0.90)--(1.51,0.61)--(1.82,0.31);
\draw[arc] (-2.69,-1.93)--(-2.73,-2.03)--(-2.76,-2.13)--(-2.78,-2.22)--(-2.79,-2.30)--(-2.79,-2.37)--(-2.77,-2.44)--(-2.74,-2.50)--(-2.70,-2.56);
\draw[arc] (2.70,2.56)--(2.65,2.60)--(2.58,2.64)--(2.51,2.67)--(2.42,2.70)--(2.22,2.74)--(1.69,2.80)--(1.41,2.85)--(1.09,2.93)--(0.14,3.21)--(-0.16,3.28)--(-0.53,3.35)--(-1.01,3.37)--(-1.58,3.29)--(-2.18,3.01);
\draw[arc] (2.54,0.00)--(2.39,0.25)--(2.22,0.47)--(2.08,0.63)--(1.94,0.75)--(1.82,0.84)--(1.71,0.91)--(1.60,0.96)--(1.51,0.99)--(1.33,1.04)--(1.25,1.05)--(1.09,1.05)--(0.95,1.03)--(0.81,1.01)--(0.68,0.97)--(0.56,0.93)--(0.38,0.86)--(0.16,0.76)--(-0.10,0.61)--(-0.33,0.47)--(-0.58,0.30)--(-0.83,0.11)--(-1.07,-0.09)--(-1.30,-0.28)--(-1.54,-0.50)--(-1.76,-0.71)--(-1.97,-0.94)--(-2.16,-1.16)--(-2.33,-1.37)--(-2.48,-1.57)--(-2.60,-1.75)--(-2.69,-1.93);
\draw[arc] (2.51,0.41)--(2.59,0.21)--(2.67,0.00);
\draw[arc] (-2.15,3.04)--(-2.03,3.11)--(-1.91,3.18)--(-1.77,3.23)--(-1.64,3.27)--(-1.50,3.31)--(-1.34,3.33)--(-1.19,3.34)--(-1.03,3.33)--(-0.87,3.32)--(-0.70,3.29)--(-0.55,3.26)--(-0.38,3.21)--(-0.21,3.15)--(-0.04,3.08)--(0.13,3.00)--(0.31,2.91)--(0.47,2.81)--(0.63,2.70)--(0.80,2.58)--(0.96,2.45)--(1.13,2.31)--(1.27,2.17)--(1.43,2.02)--(1.57,1.86)--(1.71,1.70)--(1.85,1.53)--(1.97,1.35)--(2.09,1.17)--(2.21,0.99)--(2.31,0.80)--(2.42,0.61)--(2.51,0.41);
\draw[arc] (3.10,1.99)--(3.08,2.07)--(3.04,2.14);
\draw[arc] (1.70,0.00)--(1.99,0.27)--(2.33,0.62)--(2.56,0.88)--(2.76,1.15)--(2.92,1.40)--(2.98,1.51)--(3.03,1.63)--(3.07,1.73)--(3.09,1.82)--(3.10,1.91)--(3.10,1.99);
\draw[arc] (1.92,3.19)--(2.06,3.09)--(2.19,2.97)--(2.30,2.84)--(2.40,2.69)--(2.49,2.53)--(2.56,2.35)--(2.61,2.16)--(2.66,1.95)--(2.68,1.73)--(2.69,1.50)--(2.68,1.26)--(2.66,1.03)--(2.62,0.77)--(2.57,0.51)--(2.50,0.26)--(2.42,0.00);
\draw[ray] (0,0)--(3.72,0); \draw[ray,densely dotted,line width=.5pt] (0,0)--(-3.72,0);
\fill[ink] (0,0) circle[radius=.07];
\fill[gold] (-2.73,0.00) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-2.86,0.20) {1};
\fill[gold] (2.90,-1.22) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (3.14,-1.24) {2};
\fill[gold] (-1.39,2.81) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-1.59,2.97) {3};
\fill[gold] (-0.76,-3.34) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-0.74,-3.59) {4};
\fill[gold] (2.05,2.76) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (1.88,2.56) {5};
\fill[gold] (-2.71,-2.14) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-2.51,-2.21) {6};
\fill[gold] (3.07,2.10) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (3.27,2.27) {7};
\fill[gold] (-0.97,0.00) +(-.055,-.055) rectangle +(.055,.055); \node[gold,font=\scriptsize] at (-0.93,0.22) {8};
\node[plus] at (-1.54,-0.50) {};
\node[plus] at (-1.39,2.81) {};
\node[plus] at (0.47,1.93) {};
\node[plus] at (-0.17,1.87) {};
\node[plus] at (2.51,2.67) {};
\node[minus] at (0.17,2.14) {};
\node[minus] at (1.16,1.37) {};
\node[minus] at (1.36,2.09) {};
\node[plus] at (0.81,1.67) {};
\node[minus] at (-1.14,-0.14) {};
\node[minus] at (0.14,1.67) {};
\node[minus] at (-2.62,-1.79) {};
\node[plus] at (0.07,0.71) {};
\node[plus] at (1.73,1.68) {};
\node[plus] at (2.05,2.76) {};
\node[minus] at (2.15,1.88) {};
\node[minus] at (2.59,2.26) {};
\node[plus] at (2.15,2.09) {};
\node[plus] at (2.63,2.07) {};
\node[plus] at (3.07,2.10) {};
\end{scope}
\end{tikzpicture}
\caption{The plane of $y$ for the example in Section~\ref{sec:example}, squeezed into a disk. Opposite points of the circle are the same point at infinity. Gray: the $20$ curves. Squares: the corners $y_1,\dots,y_8$. Black: the start and one half of the line $L$. Left: the contour is closed on the left. Each arc (red) begins on the left half of $L$, where it goes down, and ends at infinity. One arc passes through infinity on its way: it goes from $y_1$ to $y_7$, and from the opposite point of the circle on to $y_4$. Right: closed on the right. The arcs begin on the right half of $L$ and go up. In both pictures the dots are the $20$ points that lie on exactly one arc. Full dots give positive terms, empty dots negative terms.}\label{fig:arcs}
\end{figure}

Let $(C,K)\in U$ be \emph{general}, that is, outside finitely many hypersurfaces. We compute $I$ and integrate over $s$ first and then over $t$.

\lead{The variable $s$} Let $t$ be imaginary. By Lemma~\ref{lem:curves}(i) the equation $q_g(s,t)=0$ has no imaginary solution $s$. Its coefficient at $s^2$ is negative and does not depend on $t$. So the number of solutions with negative real part is the same for all imaginary $t$. For $t=0$ there is one, by Lemma~\ref{lem:curves}(iii). Let $s_g(t)$ be this solution. We close the contour on the left. For fixed $t$ we have $R=O(|s|^{-7})$, so by Lemma~\ref{lem:first}
\begin{equation}\label{eq:close}
\frac1{2\pi i}\int_{i\R}R\,ds=\sum_g\frac{1}{\partial_sq_g\;\kappa_a\kappa_b\kappa_c\,|N_g|\,\prod_{l\notin g}p_l(\what_g(y),y)}\qquad\text{at } y=(s_g(t),t) .
\end{equation}
This needs a remark, because several curves can share a line: the line through $y_a$ and $y_{a+1}$ belongs to all $g$ that contain $a$ and $a+1$. We move the four corners $x_i$ with odd $i$ a little, as in Section~\ref{sec:first}, such that $D_{ij}<0$ for both neighbors $j$ of $i$. These are two independent conditions for each $i$, because three neighboring corners are not on a line. Then \eqref{eq:parity} is still true, and with it Lemma~\ref{lem:curves}(i), and the coefficients at $s^2$ are still negative. For a general movement of this kind the $20$ curves are smooth and different from each other. So \eqref{eq:close} is true for general $t$. Now let the corners go back. For general $t$ the solutions $s_g(t)$ and the denominators in \eqref{eq:close} are continuous, and the denominators do not tend to zero. On the left side $|R|$ is at most a constant times $(1+|s|)^{-7}$, with the same constant for all small movements. So \eqref{eq:close} is true in the limit.

\lead{The arcs} On the curve $q_g=0$ we have the one-form
\begin{equation}\label{eq:omega}
\omega_g=\frac{dt}{\partial_sq_g\;\kappa_a\kappa_b\kappa_c\,|N_g|\,\prod_{l\notin g}p_l(\what_g(y),y)} ,
\end{equation}
and $I$ is the sum of $\frac1{2\pi i}\int\omega_g$ over the paths $P_g=\{(s_g(t),t):t\in i\R\}$. Take the hyperbola, or the one of the two lines on which $P_g$ lies, with its complex points and its points at infinity. This is a sphere, and its real points form a circle. The asymptotes are real, and $s_g(\bar t)=\overline{s_g(t)}$. So both ends of $P_g$ tend to the same point at infinity, and $P_g$ is a closed curve without self-crossings. It meets the circle of real points twice: at $t=0$ on the left half of $L$, and at infinity. There the real part of $s_g(t)$ tends to the point where the asymptote meets $L$. So this is the asymptote that meets $L$ on the left of the start. These two points divide the circle into two arcs, one on each side of $P_g$. Let \emph{the arc of $g$} be the one on the left side of $P_g$, if we follow $P_g$ with increasing $t/i$. It begins on the left half of $L$, where it goes down to $t<0$. It ends at infinity, where $t\to-\infty$ (Figure~\ref{fig:arcs}).

\lead{The points $b$} For general $(C,K)$ the poles of $\omega_g$ are simple. They are the points $b$ where a fourth $p_l$ is zero, and the point where the two lines of the curve cross. There is no pole at infinity, because $\partial_sq_g$ and the five $p_l(\what_g(y),y)$ grow like $t$. All these points are real (Section~\ref{sec:same}). Six of them lie on $L$ for all $(C,K)$: there the column $1$ of $C+xK$ is zero. Then $p_1=p_8=0$, so $g$ contains $1$ or $8$, and the only point of the curve on the left half of $L$ is the corner $y_1$ or $y_8$. So the six points lie on the right half of $L$. There is no pole on $P_g$, and the residue theorem gives
\begin{equation}\label{eq:arcs}
I=\sum_g\;\sum_{b\text{ on the arc of }g}\Res_b(\omega_g) .
\end{equation}

\lead{The right side} If we close the contour on the right, we take the solutions of $q_g(s,t)=0$ with positive real part. Their paths can meet the six points on $L$. So we first move the contour of $t$ a little to the left, where $t$ has the real part $-\varepsilon$. Here $|q_g(i\eta)|$ is at least a constant times $1+|\eta|$, as we saw in the proof of Lemma~\ref{lem:converges}, and the movement changes $q_g$ by at most a constant times $\varepsilon(1+|\eta|)$. So $R$ has no poles between the two contours, the estimates stay true, and $I$ does not change. Now the same argument gives \eqref{eq:arcs} again, because each of the two steps gives a minus sign. The arcs begin a little below the right half of $L$, go up to $t>0$, and end at infinity with $t\to+\infty$, at the other asymptote. So each of the six points lies on both of its arcs.

\section{The same points everywhere}\label{sec:same}

\lead{Four corners} Let $b$ be a pole of $\omega_g$ where a fourth $p_l$ is zero, and $S=g\cup\{l\}$. Then $b=b_S$ is the second row of a matrix $x$ with $p_i(x)=0$ for all $i\in S$. Look at the parities of the labels in $S$, in increasing order. If three of them are alternating, then $S$ contains exactly two alternating triples, $g$ and $g'$, and the two triples
\begin{itemize}
\item have the same middle corner (patterns $0010$, $0100$, and the same with $0$ and $1$ exchanged), or
\item have the same outer corners (patterns $0110$, $1001$), or
\item are $\{i,j,k\}$ and $\{j,k,l\}$ with $S=\{i<j<k<l\}$ (patterns $0101$, $1010$).
\end{itemize}
In all cases $S$ contains two neighbors $e$ and $e+1$, because labels of different parity that are not neighbors are at least three apart. So $p_e(x)=p_{e+1}(x)=0$. This means that the column $e+1$ of $C+xK$ is zero, or that the columns $e$, $e+1$, $e+2$ are parallel. Each of the two conditions describes a plane, and on this plane the other two $p_i$ are affine functions. So $S$ has two points $b_S$, and they are real and rational functions of $(C,K)$. There are $50$ sets $S$ of this kind and $18$ crossing points, together $118$ points $b$.

\begin{lemma}\label{lem:opposite}
For general $(C,K)$ the two residues at $b_S$ are opposite: $\Res_{b_S}(\omega_g)=-\Res_{b_S}(\omega_{g'})$.
\end{lemma}

\begin{proof}
Let $g=\{i,j,c\}$ and $g'=\{i,j,c'\}$. For general $(C,K)$ the point $b_S$ is a simple solution of the four equations, and it is a smooth point of both curves. So the two residues are continuous if we move the corners a little as in Section~\ref{sec:contour}, and we can suppose that the corners are in general position. For $y$ near $b_S$ let $\what(y)$ be the common zero of $p_i$ and $p_j$, and
\[
\Psi=\frac{ds\,dt}{\kappa_i\kappa_j\,(y-y_i)\wedge(y-y_j)\prod_{l\ne i,j}p_l(\what(y),y)} .
\]
By \eqref{eq:sum} $\beta_c\,p_c(\what(y),y)=\kappa_c\,q_g(y)$. Moreover $(y-y_i)\wedge(y-y_j)=\pm|N_g|\beta_c$, and the sign is the one of $y_i\wedge y_j$, because $\beta_c>0$ at the start. So the residue of $\Psi$ on the curve $q_g=0$ is $\pm\omega_g$, and on $q_{g'}=0$ it is $\pm\omega_{g'}$ with the same sign. The form $\Psi$ has simple poles on these two curves, which cross at $b_S$. So its two iterated residues at $b_S$ are opposite.
\end{proof}

So a point $b_S$ that lies on both arcs does not contribute to \eqref{eq:arcs}, and
\begin{equation}\label{eq:one}
I=\sum_b\Res_b(\omega_g) ,
\end{equation}
where the sum is over all points $b$ that lie on exactly one arc, and $g$ is the curve with this arc.

\begin{lemma}\label{lem:infinity}
Suppose that $b_S$ is at infinity for some $(C,K)\in U$, in the direction $v$. Then both curves $q_g=0$ and $q_{g'}=0$ have an asymptote with the direction $v$, and the two asymptotes meet $L$ on the same side of the start.
\end{lemma}

\begin{proof}
\emph{The four corners.} Both curves contain $b_S$, so $v$ is an asymptotic direction of both. Put $\tau_i=v\wedge y_i$. We show that there are numbers $\sigma_i$ with
\begin{equation}\label{eq:product}
D_{ik}=(\sigma_i-\sigma_k)(\tau_i-\tau_k)\qquad\text{for } i,k\in S .
\end{equation}
Take points of $U$ that tend to $(C,K)$. Their solutions $x$ of the equations $\det(x-x_i)=0$, $i\in S$, run to infinity. Let $X\neq0$ be a limit of $x$ divided by its size. Then $\det X=0$. The difference of two of the equations is linear in $x$. Divided by the size of $x$ it gives in the limit $\det(X+x_i-x_k)=\det(x_i-x_k)$ for the corners at $(C,K)$. The rows of $X$ are multiples of one vector. If the second row were zero, $y_i-y_k$ would be a multiple of this vector for all $i,k\in S$, but the corners of a triangle with interior points are not on a line. So the second row is not zero, and the vector is $v$. Subtract a multiple of the second row from the first row in all matrices $x$, such that the first row of $X$ becomes zero. This changes no determinant. Now $(w_i-w_k)\wedge v=0$, so $w_i-w_k=(\sigma_i-\sigma_k)v$, and \eqref{eq:product} follows.

\emph{The middle corner.} Let $a<b<c$ be one of the two triples. We have $D_{ac}>0$, and we name the outer corners such that $\tau_a<\tau_c$ and $\sigma_a<\sigma_c$. Because $D_{ab}\le0$ and $D_{bc}\le0$, there are only two cases:
\begin{equation}\label{eq:cases}
\text{(I)}\quad\tau_b\ge\tau_c,\ \sigma_b\le\sigma_a\qquad\text{or}\qquad\text{(II)}\quad\tau_b\le\tau_a,\ \sigma_b\ge\sigma_c .
\end{equation}
By Lemma~\ref{lem:curves}(ii) the line $\tau=0$ through the start separates $y_a$ from $y_c$, so $\tau_a<0<\tau_c$.

\emph{The asymptote.} Let $w_i=w_0+\sigma_iv$. Formula \eqref{eq:sum} for $w=w_0$ says that $q_g(y)=\sum\beta_i\sigma_i(\tau_i-\tau)$ with $\tau=v\wedge y$. The asymptote is the line $\tau=\tau^*$ on which $q_g$ is constant. If $y$ moves along this line, the changes of the $\beta_i$ are proportional to the only relation $\sum\dot\beta_i=\sum\dot\beta_i\tau_i=0$. So $q_g$ is constant if and only if the three points $(\tau_i,\,\sigma_i(\tau_i-\tau^*))$ lie on a line. We can add the same number to all $\sigma_i$, so let $\sigma_a=0$. In case (I) the points are
\[
(\tau_a,0),\qquad(\tau_c,\,\sigma_c(\tau_c-\tau^*)),\qquad(\tau_b,\,\sigma_b(\tau_b-\tau^*))\qquad\text{with }\ \tau_a<\tau_c\le\tau_b,\ \ \sigma_b\le0<\sigma_c .
\]
The second and the third number cannot have different signs, and if one of them is zero, so is the other. So $\tau_c\le\tau^*\le\tau_b$, and $\tau^*>0$. In case (II) we get $\tau_b\le\tau^*\le\tau_a<0$ in the same way. In both cases \emph{the asymptote passes the start on the side of the middle corner $y_b$.}

\emph{Both triples.} If they have the same middle corner, we are done. If they have the same outer corners $a,c$ and the middle corners $b,b'$, then $D_{bb'}>0$. So $b$ and $b'$ are in the same case of \eqref{eq:cases}, and $\tau_b$ and $\tau_{b'}$ have the same sign. In the third pattern $S=\{i<j<k<l\}$ the corners $j$ and $l$ both have different parity than $i$ and $k$. So both are in case (I) or (II) with respect to $i$ and $k$, and again in the same case because $D_{jl}>0$. So $\tau_j$ and $\tau_l$ have the same sign. But $j$ and $l$ are the outer corners of the triple $\{j,k,l\}$, so their signs are different. This means that $b_S$ is never at infinity in the third pattern.
\end{proof}

\begin{proposition}\label{prop:same}
Which of the $118$ points $b$ lie on exactly one arc is the same for all general $(C,K)\in U$. This holds for the arcs on the left and for the arcs on the right.
\end{proposition}

\begin{proof}
The set $U$ is connected (Appendix~\ref{sec:connected}). In homogeneous coordinates each $b$ is given by polynomials in $(C,K)$ without a common factor. So it is undefined only on a set of codimension at least two, and this set does not cut $U$ into pieces. We follow a point $b$ along a path in $U$ outside this set. It moves continuously, perhaps through infinity, and it stays on the same line if its curve is a pair of lines. The arcs move continuously too. So $b$ can enter or leave an arc only at one of the two ends.

\emph{The end on $L$.} Each curve has only one point on the left half of $L$. So the two lines of one curve do not cross there. If $b_S$ is there, then the arcs of $g$ and $g'$ both begin at $b_S$, and both go down. So $b_S$ enters or leaves both arcs at the same time.

\emph{The end at infinity.} The two lines of one curve are never parallel, by Lemma~\ref{lem:curves}(ii). If $b_S$ passes through infinity in the direction $v$, then by Lemma~\ref{lem:infinity} the arcs of $g$ and $g'$ both end at this point at infinity, or neither of them does. In the first case both arrive there with $t\to-\infty$. So again $b_S$ enters or leaves both arcs at the same time.

For the arcs on the right the proof is the same. The six points that always lie on $L$ are on both of their arcs, as we have seen.
\end{proof}

\section{One example is enough}\label{sec:example}

Take
\[
C=\begin{pmatrix}1&1&1&1&1&1&1&1\\0&4&6&7&8&10&11&12\end{pmatrix},\qquad
K=\begin{pmatrix}0&1&-2&3&-4&6&-11&12\\-1&1&-1&1&-1&1&-1&1\end{pmatrix}.
\]
The eight brackets of Theorem~\ref{thm:main} are between $-44$ and $-254$. Figure~\ref{fig:arcs} shows the curves and the arcs. On each side exactly $20$ of the points $b$ lie on exactly one arc. At such a point some columns of $C+xK$ are zero or parallel. These conditions describe a positroid cell of dimension $8$, and Table~\ref{tab:cells} lists the $20$ cells for the left side.

\lead{One special point} At the example the point $b$ with $6=0$, $2\pa3$ and $4\pa5$ lies on $L$, exactly where both of its arcs on the left side begin. So the example is not general. But at general points nearby this point lies on both arcs or on neither, as in the proof of Proposition~\ref{prop:same}, and for the other points $b$ nothing changes. So the same $20$ points remain there.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lr@{\hspace{2.2em}}lr@{\hspace{2.2em}}lr@{}}
\toprule
cell&term&cell&term&cell&term\\
\midrule
$2=3=0$&$0.05$&$2=0,\ 1\pa3,\ 5\pa6$&$-20.28$&$1\pa2\pa3,\ 4\pa5\pa6$&$35.66$\\
$2=5=0$&$86.63$&$2=0,\ 1\pa3,\ 7\pa8$&$-8.59$&$1\pa2\pa3,\ 6\pa7\pa8$&$30.30$\\
$2=7=0$&$114.76$&$4=0,\ 3\pa5,\ 7\pa8$&$-214.32$&$3\pa4\pa5,\ 6\pa7\pa8$&$623.88$\\
$4=5=0$&$0.27$&$5=0,\ 1\pa2,\ 4\pa6$&$-157.68$&$5=0,\ 1\pa2,\ 7\pa8$&$2003.52$\\
$4=7=0$&$709.09$&$7=0,\ 1\pa2,\ 6\pa8$&$-1362.45$&$7=0,\ 1\pa2,\ 4\pa5$&$5897.08$\\
$6=7=0$&$2.88$&$7=0,\ 3\pa4,\ 6\pa8$&$-2388.62$&$1\pa2\pa3,\ 4\pa5,\ 7\pa8$&$8.40$\\
&&$1=0,\ 4\pa5,\ 7\pa8$&$-134.13$&$1\pa2,\ 3\pa4\pa5,\ 7\pa8$&$-4201.96$\\
\bottomrule
\end{tabular}
\caption{The formula $T$. Here $2=0$ means that the column $2$ is zero, and $1\pa3$ that the columns $1$ and $3$ are parallel. The numbers are the terms at the example, in units of $10^{-10}$. Their sum is $1024.50$.}\label{tab:cells}
\end{table}

\lead{The terms} At each of the $20$ points $b$ the number $\Res_b(\omega_g)$ is an iterated residue of the form \eqref{eq:form}. So up to its sign it is the term of the cell in Table~\ref{tab:cells} \cite[Theorem~4.8]{MMP}, \cite[Theorem~13.2]{Lam}. Both are rational functions of $(C,K)$, so the sign is the same everywhere. At the example we computed the $20$ residues and the $20$ terms in exact arithmetic. They are equal, with their signs. So \eqref{eq:one} and Proposition~\ref{prop:same} say that for all general $(C,K)\in U$ the integral $I$ is the sum of the terms of the $20$ cells in Table~\ref{tab:cells}.

\lead{The formula $T$} These $20$ cells come from the BCFW recursion. Every step of the recursion splits the amplitude into smaller ones, and we can choose with which label each of them begins \cite[Definition~13.2]{E}. To get $T$, begin with the labels in the order $6,5,4,3,2,1,8,7$. In every step, let the smaller amplitude without the last label and the left factor begin one place later, and the right factor one place earlier. So the $20$ cells form a tiling of the amplituhedron \cite[Theorem~13.3]{E}, and the sum of their terms is the amplitude \cite[Section~1]{HMT}. Eight of the terms are negative, as in every formula of this kind \cite{HNT}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part (i) is Lemmas~\ref{lem:first} and \ref{lem:curves}(i). For general $(C,K)\in U$ we have just seen (ii), and (iii) for the left side. By Lemma~\ref{lem:converges} $I$ is continuous on $U$. So is the amplitude, because it is finite if no bracket $\br{i\,i{+}1\,j\,j{+}1}$ is zero \cite[Proposition~3]{HNT}. So (ii) holds on all of $U$. For the right side the $20$ points at the example belong to the cells of Table~\ref{tab:cells} with every label increased by one, where $8$ becomes $1$. Again the residues are the terms.
\end{proof}

Part (iii) is a statement about general points. At special points single terms can be infinite, and only their sum is finite. If we begin with another label, all statements stay true, because the amplitude, the signs of the eight brackets and the column rule $9\to-1$ do not change when we turn the labels.

\lead{Checks} The proof uses a computation only for the example. The programs that come with this paper also test the statements at $18$ random points in $U$, with all eight first labels, and at $72$ moments at which a point $b_S$ passes through infinity. At the example plain numerical integration of $R$ over the imaginary plane gives the amplitude to five digits.

\section{What the integral does not do}\label{sec:limits}

\lead{Other signs} If one of the eight brackets is positive, the integral can still be the amplitude, it can be a different number, or $R$ can have a pole at an imaginary $y$. All this happens at one point: let $C$ have the columns $r_i(1,s_i)$ and $K$ the columns $(-1)^i(u_i,1)$ with
\[
s=(0,1,2,3,4,7,8,9),\qquad u=(0,1,4,5,6,7,8,9),\qquad r=(1,1,1,1,5,6,1,1).
\]
Here only $\br{2347}$ is positive. With the first label $2$ exactly one $q_g$ has zeros at imaginary $y$, at two opposite points. So $R$ has poles there by \eqref{eq:polar}. The integral still converges, because near such a point of the plane $|R|$ grows only like one over the distance. Numerically it is $0.9969$ times the amplitude. With the other first labels there are no such zeros, no asymptote goes through the start, and at most four of the curves have a common asymptotic direction. So the integral converges as in Lemma~\ref{lem:converges}, and we computed it exactly by residues. With the first label $5$ or $6$ it is the amplitude. With the first label $1$ it is $0.99757$ times the amplitude, and with $3,4,7,8$ it is also different, but only by about $10^{-8}$. We do not know an integral that works for all signs. The formula $T$ itself is true everywhere.

\lead{One row at a time} The integral over the first row has to be done for real $y$, before $y$ becomes imaginary. On the flat surface where both rows are imaginary, $w=i\omega$ and $y=i\eta$, every $p_i$ has zeros. By \eqref{eq:corner} $p_i=0$ means $\omega\wedge\eta=w_i\wedge y_i$ and $\omega\wedge y_i=-w_i\wedge\eta$, and if $\eta$ is not parallel to $y_i$, these two equations have a real solution $\omega$.

\lead{No volume} For $k=1$ the amplitude is a volume, and the integral \eqref{eq:six} is one way to see it. For $n=8$ and $k=2$ the integral does not give a volume in the same way. It would if $R$ were the Laplace transform of a positive measure. Then $\log R$ would be convex on the region around the start in which all $q_g$ are positive. But we found a point of $U$ and $y-h$, $y$, $y+h$ in this region with $R(y)^2>1.02\,R(y-h)\,R(y+h)$.

\lead{Other cases} For the $m=2$ amplituhedron the first case with quadratic $p_i$ is $n=6$ and $k=2$. Mohammadi, Monin and Parisi describe the points $b$ of this case and list, up to rotation, what they call its good triangulations \cite[Example~4.16]{MMP}. The same integral showed the same picture there at $20$ random points with the right signs, with six cells on each side. For nine and more particles we have no such integral.

\appendix
\section{The region is connected}\label{sec:connected}

\emph{The set $U$ is connected.} Let $c_{ab}$ and $k_{ab}$ be the absolute values of the minors of $C$ and $K$. If we change the signs of every second column of $K$ and reflect it, its minors with $a<b$ are positive, and we write $k_a$ for its columns. So $(C,K)$ is a pair of $2\times8$ matrices with positive minors, and in both the label $a+8$ is minus the label $a$. (We can normalize the rows as in the text, continuously in $C$ and $K$.) Expand the minor of Section~\ref{sec:corners} with the columns $a,b,c,d=i,i{+}1,i{+}3,i{+}4$ along the rows of $K$: then $\kappa_i\kappa_{i+3}D_{i,i+3}=-H(ab|cd)$ with
\[
H(ab|cd)=c_{ac}k_{bd}+c_{bd}k_{ac}+c_{ad}k_{bc}+c_{bc}k_{ad}-c_{ab}k_{cd}-c_{cd}k_{ab} .
\]
So $U$ is given by the eight conditions $H>0$ for $(12|45)$, $(23|56)$, $(34|67)$, $(45|78)$, $(56|81)$, $(67|12)$, $(78|23)$, $(81|34)$. Each $H$ is linear in the pair of columns $(C_a,k_a)$ of one label. So if the other labels are fixed, the possible pairs for the label $a$ form a convex set.

Take away the labels $1$, $5$ and $3$, one after the other, with all conditions that contain them. No condition is left for the labels $2,4,6,7,8$, and the pairs of positive $2\times5$ matrices form a connected set. So it is enough to show that the labels $3$, $5$ and $1$ can be put back, in this order: then in every step the fibers are convex and not empty.

\lead{Near a neighbor} Let the new label $a$ lie between its neighbors $e$ and $b$, and consider the condition $H(ab|cd)>0$. It holds if the pair $(C_a,k_a)$ is $(C_b,0)$ or $(0,k_b)$. At $(C_e,0)$ and $(0,k_e)$ the values of $H$ are
\[
c_{ec}k_{bd}+c_{ed}k_{bc}-c_{eb}k_{cd}\qquad\text{and}\qquad c_{bd}k_{ec}+c_{bc}k_{ed}-c_{cd}k_{eb} .
\]
They are not both $\le0$. Otherwise $c_{eb}c_{cd}\,k_{eb}k_{cd}\ge c_{ec}c_{bd}\,k_{ec}k_{bd}$. But $c_{ec}c_{bd}=c_{eb}c_{cd}+c_{ed}c_{bc}$ by Pl\"ucker's relation, and the same holds for $k$.

\lead{The labels $3$ and $5$} When they are put back, only two conditions contain the new label, one with each neighbor. At a neighbor the two pairs are good for the condition with this neighbor, and one of them is good for the other condition too. Then a pair near it, with both vectors in the open cones between the neighbors, is also good for both.

\lead{The label $1$} It lies between $8$, with a minus sign, and $2$. There are four conditions: $(12|45)$ and $(67|12)$ with the neighbor $2$, and $(81|34)$ and $(56|81)$ with the neighbor $8$. If one of the pairs $(C_2,0)$, $(0,k_2)$, $(-C_8,0)$, $(0,-k_8)$ is good for all four, we are done. If not, then one of the two pairs at the neighbor $2$ is bad for $(81|34)$ and the other one for $(56|81)$, and one of the two pairs at the neighbor $8$ is bad for $(12|45)$ and the other one for $(67|12)$. Up to an exchange of $C$ and $k$ there are two cases.

\emph{First case: $(C_2,0)$ is bad for $(81|34)$, and $(0,-k_8)$ is bad for $(12|45)$.} Take the pair $(\lambda C_2,-\mu k_8)$ with $\lambda,\mu>0$. It is good for $(67|12)$ and $(56|81)$. The other two are $H(12|45)=\lambda G-\mu M$ and $H(81|34)=\mu G'-\lambda M'$ with
\[
G=c_{24}k_{25}+c_{25}k_{24},\quad G'=c_{38}k_{48}+c_{48}k_{38},\quad0\le M<c_{45}k_{28},\quad0\le M'<c_{28}k_{34} .
\]
Good $\lambda$ and $\mu$ exist if $MM'<GG'$. This is true: $MM'<c_{28}c_{45}\,k_{28}k_{34}<c_{25}c_{48}\,k_{24}k_{38}<GG'$.

\emph{Second case: $(0,k_2)$ is bad for $(81|34)$, and $(-C_8,0)$ is bad for $(67|12)$.} Take the pair $(-\mu C_8,\lambda k_2)$. In the same way we need $MM'<GG'$ for
\[
G=c_{26}k_{27}+c_{27}k_{26},\quad G'=c_{38}k_{48}+c_{48}k_{38},\quad0\le M<c_{28}k_{67},\quad0\le M'<c_{34}k_{28} .
\]
The labels that are already there satisfy $H(34|67)>0$. So
\[
MM'<c_{28}k_{28}\,c_{34}k_{67}<c_{28}k_{28}\,(c_{36}k_{47}+c_{47}k_{36}+c_{37}k_{46}+c_{46}k_{37})<GG' .
\]
The last step is Pl\"ucker's relation for each of the four terms, for example $c_{28}c_{36}<c_{26}c_{38}$ and $k_{28}k_{47}<k_{27}k_{48}$.\hfill\qedsymbol

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. Two of the cited papers, \cite{HMT} and \cite{HNT}, have not been refereed. No priority claim is made.\par}

\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2027 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under the
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0}.\end{minipage}

\end{document}